\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}

\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\newcommand{\proofat}[1]{\hfil\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}}

\title[Small steps in powerful progressions]{The least common difference of three powerful integers via a relative height comparison}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\dedicatory{Research manuscript}
\date{December 23, 2026}
\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={The least common difference of three powerful integers via a relative height comparison},pdfsubject={Number theory and arithmetic geometry}}

\allowdisplaybreaks[2]
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}

\begin{document}
\begin{abstract}
Among three-term progressions of positive powerful integers
with centre below $2^{64}$ and positive step at most $24$, an
exhaustive computation leaves only $1,25,49$. We extend this
classification to every height using the independent-orders theorem
and relative change of coefficients of OpenAI over the real quadratic
field of discriminant twelve. For each profile we certify the local
dyadic savings over the entire interval of possible first-coefficient
valuations. The arithmetic argument combines a dyadic estimate for a
square pole with a search on two squarefree coefficients. A continued-fraction
test handles bounded coefficients, while the complementary ranges
admit a direct search. A separate profile for general steps gives
$x<2^{34}a\max\{d/a,\operatorname{rad}(d)^{12.409}\}$ for centre
$x$, step $d$ and $a=\gcd(x,d)$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For each prime $p$, let $v_p(n)$ denote its exponent in a
positive integer $n$. We call $n$ \emph{$k$-full} if every
positive exponent is at least $k$, and \emph{powerful} if it
is $2$-full. In particular $1$ is $k$-full for every $k$.

How small can the common difference of three distinct positive
powerful integers be? The three squares $1,25,49$ form an
arithmetic progression with common difference $24$. Write
$d_{\min}$ for the least positive difference among all such
progressions. The example occurs already in Chan's discussion of
progressions among squares \cite{chanAP}. We ask whether a
smaller step or a second progression at equality is possible.
The finite result in Theorem~\ref{front24} answers both questions
for centres below $2^{64}$. The comparison proved in
Proposition~\ref{hyp:step24} extends this answer to arbitrary height.

For a progression $x-d,x,x+d$ of powerful integers, the identity
\[
             x^2-(x-d)(x+d)=d^2
\]
gives a gap between a fourth-full square and a powerful product.
Only primes dividing $d$ can divide the gap. Retaining this prime
support shortens the search interval when $d$ has repeated
factors. At $d=12$, for example, the radical is $6$, which saves
more than twelve bits in the bound for the centre when
$\gcd(x,d)=1$.

OpenAI \cite[Theorem~1.2]{g18:emw} gives a lower bound for the
common difference in terms of the centre. Pham
\cite[Theorems~1.1 and 1.3]{pham26} treats the two smallest
differences and gives a bound sensitive to $\gcd(x,d)$.
We study two explicit specializations of the spectral framework
of OpenAI \cite{ASH9}. Both use its Theorem~10.2 and
Lemma~10.3. The first yields a gap inequality that retains the
prime support of the step. The second takes advantage of square
poles. We derive the common relative comparison in
Proposition~\ref{hyp:step24} and prove the general gap bound
in Appendix~\ref{sec:bothgap}. The computations of the finite
intervals can be tested separately from these external results.

For the asymptotic span
problem, justin \cite{span} obtains a larger exponent under a
different radical inequality. Section~\ref{sec:comparison}
compares the ranges in which these estimates apply.

\subsection{Main results}
The reduction by $a=\gcd(x,d)$ shortens the step, but some prime orders may fall below two. Our first bound assigns a cost only to the primes at which such a loss or a pole can occur.

For the first estimate define the order profile, its measure,
mass and proportion of double readings by
\[
 o(z)=\mathbf1_{[1,11)}(z)+\mathbf1_{[12/5,48/5)}(z),\quad
 dR(z)=dz/z^2,
\]
\[
 R=\int o\,dR=215/176,\qquad
 \lambda=\frac{1}{R}\int_{o=2}dR=11/43.
\]
Write $I_1(t;c,\tau)=\min(t/2,c-t/2)$ and
$I_2(t;c,\tau)=\min(t,\tau,2c-t)$. For $0\le\tau\le1$ put
\[
 s_\tau=\frac{12}{R}\left(\int_{[1,11)} I_{o(z)}(z/6;1,\tau)\,dR(z)
 -\frac{\log2}{6}\right).
\]
The scalar $\tau$ here is a coefficient depth. The letter $d$
always denotes the step in the progression bounds. We use natural
logarithms and write $\operatorname{rad}(d)=\prod_{p\mid d}p$.

\begin{introtheorem}[Prime support of the common difference]\label{front0}
Using \cite[Theorem~10.2 and Lemma~10.3]{ASH9}, for positive
integers $x>d$ with $x-d,x,x+d$ powerful and $a=\gcd(x,d)$, one has
\[
 x<2^{34}a\max\{d/a,\operatorname{rad}(d)^\gamma\}
 \le 2^{34}d^\gamma,\qquad
 \gamma=\frac{22(11/43)}{s_{3/4}-1}<12.409.
\]
\proofat{h18:apsection}
\end{introtheorem}

For a fixed difference this estimate suggests a finite range for the reduced centre. The following searches test the indicated intervals independently of the height inequality.

\begin{introproposition}[Additional finite intervals]\label{fronta}
For a progression of positive powerful terms $x-d,x,x+d$, put $a=\gcd(x,d)$ and $u=x/a$. The searches in Sections~\ref{sec:addsteps} and~\ref{sec:steps1112} return no such progression in the following ranges.
\[
\begin{array}{c|rrrrr}
d&6&7&10&11&12\\\hline
\text{strict upper bound on }u&2^{67}&2^{69}&2^{76}&2^{77}&2^{67}
\end{array}
\]
For the first four columns $a=1$ is necessary. At $d=12$ both $a=1$ and $a=4$ are tested.
\proofat{sec:addsteps}
\end{introproposition}

The remaining differences are one and prime powers. The highest cost among the single-prime cases occurs at five, where a sharper dyadic estimate brings the height inside the tested interval.

\begin{introcorollary}[Exclusion through twelve]\label{frontb}
Using \cite[Theorem~10.2 and Lemma~10.3]{ASH9} and the finite tests
through twelve, every progression of positive powerful integers with centre $x$ and step $0<d<x$ satisfies
\[
 x<2^{34}d^{12.409},\qquad d\ge13 .
\]
\proofat{sec:steps1112}
\end{introcorollary}

To reach the first example we use two squarefree coefficients at once. This gives a finite range for each step through $24$ and permits a fresh height calculation that includes five without its separate refinement.

\begin{introtheorem}[Minimum and equality]\label{front24}
For positive powerful integers $x-d,x,x+d$ with $d>0$,
the finite searches give
\[
 x<2^{64},\quad d\le24\quad\Longrightarrow\quad
 (x-d,x,x+d)=(1,25,49).
\]
Using \cite[Theorem~10.2 and Lemma~10.3]{ASH9} through
Proposition~\ref{hyp:step24}, the same implication holds
with the condition $x<2^{64}$ removed. In particular,
\[
 d_{\min}=24 .
\]
\proofat{sec:equality24}
\end{introtheorem}

\section{Proof strategy and dependencies}
Two arguments use the same reduction of the centre but different comparisons. The first studies growth with $d$ and leads to the bound $d\ge13$. The second treats the finite set of steps through $24$. Its search can be verified separately from the comparison.
In particular, the proof of the minimum uses the short profile
directly. It requires neither the variable-gap inequality nor the
counted Witt estimate in Section~\ref{ap:counted}. The latter
gives a separate finiteness argument for each fixed difference.

\begin{center}
\begin{tikzpicture}[font=\small,
 nodestep/.style={draw=black!70,rounded corners=1.4pt,align=center,text width=6.32cm,minimum height=1.04cm,inner sep=3pt},
 main/.style={nodestep,fill=black!5,very thick},
 outer/.style={nodestep,dashed,draw=citeblue},
 cond/.style={nodestep},
 arr/.style={-{Stealth[length=1.8mm]},semithick,draw=black!75}]
\node[outer] (ext) at (0,1.9) {Spectral comparison \cite{ASH9}\\via Proposition~\ref{hyp:step24}};
\node[cond] (b00) at (-3.64,-0.0) {Gap estimate, Proposition~\ref{g18:input}};
\node[cond] (refin) at (3.64,0) {Dyadic refinement at $d=5$\\in Proposition~\ref{g18:input}};
\draw[arr] (ext)--(b00);\draw[arr] (ext)--(refin);
\node[main] (b01) at (-3.64,-1.78) {Theorem~\ref{front0} via Theorem~\ref{h18:ap}};
\draw[arr] (b00) -- (b01);
\node[nodestep] (b10) at (3.64,-1.78) {Previous steps, Theorem~\ref{h18:steps}};
\node[main] (b11) at (3.64,-3.56) {New finite tests, Proposition~\ref{fronta}};
\draw[arr] (b00) -- (b10);
\draw[arr] (refin) -- (b10);
\node[main] (join) at (0,-5.34) {Combined implication, Corollary~\ref{frontb}};
\draw[arr] (b01.south) -- (join.north west);
\draw[arr] (b11.south) -- (join.north east);
\draw[arr] (b10.east) -- ++(.22,0) |- (join.east);
\end{tikzpicture}
\end{center}
\noindent\small Solid arrows indicate logical dependence. Heavy boxes identify the main statements. The blue frame identifies the external input and its specialization.\normalsize

The earlier searches cover $1$ through $5$, as well as $8$ and $9$.
The five remaining differences below thirteen require six searches,
since $d=12$ allows two common divisors. Raising the height bounds
to the thousandth power reduces the comparison with the search
limits to integer arithmetic.

The second calculation replaces the estimate at five along
with the other short-step bounds. Its two branches meet only
when we remove the restriction on the centre.
\begin{center}
\begin{tikzpicture}[font=\small,nd/.style={draw,rounded corners=1.5pt,minimum height=11mm,text width=6.1cm,align=center},hi/.style={nd,very thick,fill=black!4},imp/.style={nd},arrow/.style={-{Stealth[length=1.8mm]},semithick}]
\node[imp] (a) at (-3.55,0) {Relative profile\\Proposition~\ref{hyp:step24}};
\node[nd] (b) at (3.55,0) {Two coefficients and tails\\Lemma~\ref{lem:cf24}, Section~\ref{sec:cf24}};
\node[nd] (c) at (-3.55,-1.8) {Dyadic pole and height intervals\\Lemma~\ref{lem:squarepole}, Theorem~\ref{thm:step24height}};
\node[hi] (d) at (3.55,-1.8) {Finite exclusion at $2^{64}$\\Theorem~\ref{thm:step24finite}};
\node[hi] (e) at (0,-3.7) {Minimum and equality\\Theorems~\ref{thm:step24}, \ref{thm:equality24}, \ref{front24}};
\draw[arrow] (a)--(c);\draw[arrow] (b)--(d);
\draw[arrow] (c.south)--(e.north west);
\draw[arrow] (d.south)--(e.north east);
\draw[arrow] (b.east)--++(.23,0) |- (e.east);
\end{tikzpicture}
\end{center}
The second argument uses one profile for the whole finite
step problem. Its role is to bound the centre. The finite
exclusion below $2^{64}$ and the test for equality within this
range use only the right branch.

\section{The gap estimate used here}\label{ap:input}
The square identity in the introduction turns the step into a pole of even order. The following local costs retain this information before the prime sums are estimated by a radical. Write $A,B$ for distinct coprime positive integers, $K'=|A-B|$, $M=\max(A,B)$ and $z_+=\max(z,0)$.
Use $m=v_p(A)$, $n=v_p(B)$ and $\ell=v_p(K')$, of which at most
one is positive. Define the nonnegative weight
\[
 W_p=\begin{cases}
 16(3-m)_+&m>0,\\
 24(2-n)_+&n>0,\\
 \eta_p\big((12-\ell)_++(36-\ell)_+\big)&\ell>0,\\
 0&\text{otherwise},
 \end{cases}
\qquad
 \eta_p=\begin{cases}
 0&p\ge5,\ p\mid\ell,\\
 1&\text{otherwise}.
 \end{cases}
\]

We use the profile $o$, mass $R$, double proportion $\lambda$
and integrated coefficient $s_\tau$ defined in the introduction.
For $k\ge4$ let $\sigma=s_{1-1/k}$ and $\Lambda_p=\lambda W_p+.579\mathbf1_{\{0<v_p(A)<k\}}$.
\begin{prop}[Gap inequality and refinement at five]\label{g18:input}
Use the relative comparison of Proposition~\ref{hyp:step24}.
For the coprime endpoints above and an integer $k\ge4$ set
$L_k=\sum_p\Lambda_p\log p$. Then
\begin{equation}\label{h18:strong}
 M<2^{h(k)}\max\{K',\exp(L_k/(\sigma-1))\}.
\end{equation}
The full list, needed for centres of arbitrarily high order, is
\[
\begin{array}{c|cccccc}
 k&4&5&6&7\text{--}8&9\text{--}14&\ge15\\ \hline
 h(k)&68&64&62&60&59&58 .
\end{array}
\]
\emph{Refinement at step five.} Put $s=s_{2/3}$, $e=s_{3/4}-s$,
$b_4=[3e-3(s_{5/6}-s_{3/4})]_+$ and $Y=2^{115}-1$. For $A=x^2$, $B=x^2-25$ coprime with $x-5,x,x+5$ powerful, $x$ even and $A\ge 25\cdot2^{115}$, we have
\begin{align*}
 (s_{3/4}-1)\log A &\le C_{115}+e/Y+b_4\log3+44\lambda\log5
                          +(t_m+1.1255)\log2,\\
 t_m&=\begin{cases}-2.9645+6e&4\le m\le6,\\-2.9425+7e&m\ge7,\end{cases}\qquad m=v_2(A),\\
 C_{115}&=4.8745\log2+8.4665\log3+48\Phi+E_\infty+s/Y,\\
 E_\infty&=18\log(1+(11.4/Y)^{1/18})+6(32/Y)^{1/6}+32/2^{115}.
\end{align*}
In this formula take $\Phi=.145624$.
\proofat{sec:bothgap}
\end{prop}
Both estimates follow from the longer of the two profiles in
Proposition~\ref{hyp:step24}. The shorter profile gives a
separate proof of the classification through $24$.

\paragraph{Evaluation of the gains.}
The breakpoints of the integrand on a double interval are $6d$ and $6(2-d)$ and on a single interval the breakpoint is $6$. Intersect each interval with these cuts. A piece $az+b$ on $[l,h]$ contributes $a\log(h/l)+b(1/l-1/h)$. This gives
\[
\begin{gathered}1.36636678<s_{2/3}<1.36636679,\qquad
1.45353920<s_{3/4}<1.45353921,\\
1.51308064<s_{5/6}<1.51308065.\end{gathered}
\]
For a logarithm reduce the argument by powers of two to $1\le z\le2$ and use the first forty odd terms for $t=(z-1)/(z+1)$. The error in $2\sum_{j=0}^{39}t^{2j+1}/(2j+1)$ is at most $2t^{81}/(81(1-t^2))$. Apply the same bound at $z=2$. We use these intervals also for Figure~\ref{fig:exponents}.

\section{The common difference of three powerful integers}\label{h18:apsection}

OpenAI \cite[Theorem 1.2]{g18:emw} gives $d\ge3$ and
$d>x^{1-3/\sqrt{10}}/52$ for the progression below. In terms of
the centre the latter estimate is $x<(52d)^{10+3\sqrt{10}}$.
The following estimate uses the classical identity
$x^2-(x-d)(x+d)=d^2$. It is useful here that the pole has
even order and the centre contributes a fourth-full square.
These facts remain available away from the common divisor.

\begin{thm}[Powerful progressions]\label{h18:ap}
Let $x>d>0$ be integers such
that $x-d,x,x+d$ are powerful. Write $a=\gcd(x,d)$, $u=x/a$,
$v=d/a$ and $\gamma=22\lambda/(s_{3/4}-1)<12.409$. Then
\[
 x<2^{34}a\max\{v,\operatorname{rad}(d)^\gamma\}
   \le 2^{34}d^\gamma .
\]
If $a=1$ and $d$ is seven-full, one has $x<2^{34}d$.
The same linear estimate holds when each positive order $j$ of
$d$ is either at least seven or divisible by its prime $p\ge5$,
provided $a=1$.

More generally if $x$ is $r$-full, $r\ge2$, the first
display holds with $34$ replaced by $h(2r)/2$ and $\gamma$
replaced by
\[
   \gamma_r=\frac{22\lambda}{s_{1-1/(2r)}-1}.
\]
For $r\ge3$, $a=1$ and $d$ six-full one has
$x<2^{h(2r)/2}d$.
\end{thm}

\begin{proof}
Apply \eqref{h18:strong} for $k=4$ to $A=u^2$, $B=u^2-v^2$.
The pair is coprime, $M=u^2$, $K'=v^2$. Outside $a$ the
three factors $u,u-v,u+v$ are powerful at each prime. Thus
a charge there can only come from $p\mid v$, where $\ell\ge2$
and $\Lambda_p\le44\lambda$. At $p\mid a$ the same pole
estimate holds, and away from a pole a positive numerator
order is at least two, giving charge at most $16\lambda+.579$.
A positive order on $B$ costs at most $24\lambda$. Thus
\[
 L_4\le\sum_{p\mid d}\max\{44\lambda,16\lambda+.579,24\lambda\}\log p
 =44\lambda\log \operatorname{rad}(d).
\]
Taking square roots in \eqref{h18:strong} gives
$u<2^{34}\max\{v,\operatorname{rad}(d)^\gamma\}$. If $p\mid a$ then $p^2\mid x$, and
$p^2\mid x+d$, so $p^2\mid d$. Thus
$v_p(a)\le v_p(d)\le\gamma(v_p(d)-1)$, since $\gamma>2$.
Consequently $a\operatorname{rad}(d)^\gamma\le d^\gamma$,
and $av=d\le d^\gamma$. For $a=1$
the only charges are at poles. If $j\ge7$, then $\ell=2j\ge14$ and
$\lambda W_p\le22\lambda<14(s_{3/4}-1)\le\ell(s_{3/4}-1)$. At a prime $p\ge5$ dividing $j$ the charge vanishes. Consequently $L_4\le(s_{3/4}-1)\log(v^2)$, giving the asserted linear estimate.

For general $r$ take $k=2r$ in \eqref{h18:strong}. The charge
outside $a$ is still supported on the poles since there the
square of the centre is $2r$-full. The short-order penalty at
a prime of $a$ is uniformly bounded by $.579$, independently of
$r$. Thus every estimate holds with the indicated substitutions,
as $\gamma_r\ge22\lambda/(s_1-1)>2$. In the last assertion
$\ell\ge12$ and $\sigma\ge s_{5/6}$, so
$\lambda W_p\le24\lambda<12(s_{5/6}-1)\le(\sigma-1)\ell$. These estimates also prove Theorem~\ref{front0}.
\end{proof}

The exponent in this inequality is lower than $10+3\sqrt{10}$
under the indicated relative input. The factor $a$ and the
radical have been displayed because the last bound alone
can greatly overestimate the range of a finite verification.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=1.5cm,y=.43cm]
\foreach \y in {10,12,14,16,18,20}{
\draw[black!15] (0,\y)--(7.7,\y);
\node[left] at (0,\y) {\y};}
\draw[black!65] (0,20.4)--(0,9.3)--(7.7,9.3);
\draw[citeblue,dashed,thick] (0,19.487)--(7.7,19.487);
\node[below left,text=citeblue] at (7.7,19.46) {OpenAI \cite[Theorem~1.2]{g18:emw}, $10+3\sqrt{10}$};
\node[anchor=west] at (0,21.15) {Exponent of $d$ in the upper bound for $x$};
\foreach \i/\r/\y in {1/2/12.409,2/3/10.969,3/4/10.551,4/5/10.370,5/6/10.274,6/8/10.181,7/10/10.139}{
\draw[urlgreen,line width=1.2pt] (\i,9.32)--(\i,\y);
\fill[urlgreen] (\i,\y) circle (2pt);
\node[above,text=urlgreen] at (\i,\y) {\y};
\node[below] at (\i,9.3) {$\r$};}
\node at (3.85,7.4) {Minimum positive order $r$ at the centre};
\end{tikzpicture}
\caption{Growth exponents for powerful progressions. The vertical axis is truncated. Green values round $\gamma_r$ upwards. Only $r=2$ uses the same fullness conditions as the blue comparison. The estimates use different spectral comparisons.}\label{fig:exponents}
\end{figure}
\section{Prime-power steps and the dyadic refinement}
When $d=q^i$, reduction leaves a single possible pole. If that pole disappears entirely, the remaining issue is a possible order of one at $q$ in a reduced term. We include both possibilities in the enumeration.

\begin{thm}[Exclusion of small steps and two families]\label{h18:steps}
No progression as in
Theorem~\ref{h18:ap} has difference in
\[
 \{2^i:0\le i\le13\}\ \cup\ \{3^i:0\le i\le12\}\ \cup\ \{5\}.
\]
In particular $d\ge6$.
\end{thm}
\begin{proof}
We first derive the finite intervals. For a prime power $d=q^i$
write $v=q^j$, $0\le j\le i$. When $j>0$ the three reduced
integers are prime to $q$, hence powerful everywhere. The sole
possible charge is $\lambda W_q$ with $\ell=2j$. Consequently
\[
 \log_2 u <34+\log_2 q\max\left\{j,\,
 \frac{\lambda((12-2j)_++(36-2j)_+)}{2(s_{3/4}-1)}\right\}.
\]
For $q=2$ the right hand side is at most $47$ and $u$ is odd.
For $q=3$, $u$ is even since for odd $u$ one neighbour would be
exactly divisible by two. The list of strict upper exponents
for $j=1,\ldots,12$ is
\[
             54,52,51,49,48,46,46,47,49,50,52,54 .
\]
The term $j$ in the maximum matters in the last six intervals.

If $v=1$ all three reduced entries are powerful away from
$q$. At $q=2$ an even $u$ incurs at most $16\lambda+.579$.
For odd $u$ we have $8\mid u^2-1$ and there is no cost.
Thus $u<2^{40}$ since $16\lambda+.579<12(s_{3/4}-1)$.
At $q=3$ the centre must be even. The possible costs are
at most $24\lambda$, and $24\lambda\log3<
22(s_{3/4}-1)\log2$ gives $u<2^{45}$. These two relaxed tests
include $d=1$.

For $d=5$ we have $5\nmid x$ by the argument about $p\mid a$
and again $x$ is even. We require a small improvement of the
dyadic constant. Now $m=2v_2(x)\ge4$. For $4\le m\le6$ the refined bound uses
$-2.9645+6e$ as a common upper bound in place of $-1.1255$.
For $m\ge7$ the refinement at $c=m-5$ costs at most $7e$
above $-2.9425$, since $\sigma=s_{3/4}$. Both cases save at
least $1.20\log2$. If $x\ge2^{60}$, then
$M=x^2\ge2^{115}\cdot25$. Use the second part of Proposition~\ref{g18:input}.
Here $b_4<.083$, and the upper estimate minus the proposed
lower estimate is bounded by
\[
 C_{115}+\frac e{2^{115}-1}+.083\log3+44\lambda\log5
   -1.20\log2-120(s_{3/4}-1)\log2<-.435 .
\]
Rounding both roots in $E_\infty$ upwards to multiples of $10^{-15}$ by integer powering and using the preceding logarithm series gives an upper endpoint below $-.43504$ in \texttt{gains.py}. This contradiction gives $x<2^{60}$.

We detail the finite test so its arithmetic part can be
repeated independently. For each bound $2^H$ and step $v$
generate all $v<u<2^H$ of the prescribed parity and
coprimality type. For powerful centres write $u=r^2 b^3$
with $b$ squarefree. Uniqueness follows by taking the odd
orders into $b$ and halving the remaining orders after
subtracting three at each such prime. No coprimality of $r$
and $b$ is imposed. In a test allowing one exceptional prime
$q$, append $u=q r^2b^3$ with $q\nmid rb$ to include centres
of order exactly one. In either loop with multiplier $f=1,q$
use $fb^3<2^H$ and
$r\le\lfloor\sqrt{(2^H-1)/(fb^3)}\rfloor$.
The lower cutoff is imposed after generation.

Test $u-v$ and $u+v$ by removing powers of two. Both neighbours
are odd whenever two is required to be tested. For the ternary
exception remove powers of three as well. For each other odd
prime at most $8192$ divide out all copies, rejecting an order
of one. A residual has at most four prime factors counted
with multiplicity, since all inputs are below $2^{61}$ and
$8192^5=2^{65}$. Its allowed nonempty multiplicity partitions
are $2,3,4,2+2$. Thus the final test is exactly a square or
a cube, including one. The roots in the independent implementation \texttt{small.cpp} are
corrected by integer inequalities. The neighbour values,
correcting powers and products of the enumeration fit in
unsigned $64$-bit integers. In particular the largest candidate
root plus one has square or cube below $2^{62}$.

The counts are as follows. The first column designates the
exception $q$ for $v=1$ and the base of the step otherwise.
The ternary and quinary rows require even centres. For $j>0$
the centre is prime to the indicated base. In the last row
the step is five.
\[
\begin{array}{c|r|r|r@{\qquad}c|r|r|r}
 q&j&H&\#u&q&j&H&\#u\\\hline
2&0&40&2855679&3&0&45&10706328\\
2&1&47&9504716&3&1&54&102721378\\
2&2&47&9504716&3&2&52&51345811\\
2&3&47&9504716&3&3&51&36300732\\
2&4&47&9504715&3&4&49&18142935\\
2&5&47&9504713&3&5&48&12825856\\
2&6&47&9504712&3&6&46&6409194\\
2&7&47&9504709&3&7&46&6409179\\
2&8&47&9504706&3&8&47&9066721\\
2&9&47&9504702&3&9&49&18142844\\
2&10&47&9504696&3&10&50&25663377\\
2&11&47&9504686&3&11&52&51345515\\
2&12&47&9504671&3&12&54&102720855\\
2&13&47&9504652&5&1&60&1079921477\\
\end{array}
\]
All $1\,658\,138\,991$ centre and step tests have zero hits.
For an independent count, at an exceptional prime one may instead
write $u=q^\epsilon r^2 b^3$ with $q\nmid b$,
$\epsilon\in\{0,1\}$ and no restriction on $v_q(r)$. Now
$\epsilon$ is the parity of $v_q(u)$. For fixed $b,\epsilon$
the two integer square roots at $v$ and $2^H-1$ give the
interval of $r$. Counting its even or odd members and removing
multiples of the forbidden prime gives the same table, as reproduced by \texttt{small.cpp}. This implementation uses the parity decomposition and tests both
neighbours after removing every factor of the exceptional prime.
\end{proof}

\section{Additional finite tests using the largest squarefree coefficient}
\label{sec:addsteps}

We record separate CPU searches for three small squarefree steps.
All comparisons with unbounded heights come after the finite tests.
Write $X_i=x+(i-1)d$ for $0\le i\le2$ and $x>d$.

\paragraph{Choosing a coefficient.}
For $d\in\{6,7,10\}$, if a prime $p\mid d$ divides any term,
it divides all three. Powerfulness would imply $p^2\mid d$.
Thus all terms are coprime to $d$. For even $d$ the terms are
odd. For $d=7$ an odd centre would leave an endpoint of exact
order one at two. Hence $4\mid x$ and both endpoints are odd.
These facts imply pairwise coprimality, since a common prime
would divide $2d$. For $3\nmid d$ exactly one term is a
multiple of three, so $x\equiv0,d$ or $-d\pmod9$.

Write $X_i=b_i^3 y_i^2$ with $b_i$ positive and squarefree.
The product of the primes with odd valuation in $X_i$ is $b_i$,
including $2$ if its valuation is odd. The remaining exponents after
subtracting three there are even and nonnegative. This expression
is unique and allows common prime divisors of $y_i,b_i$.
At least one $b_i>1$. For even $d$ the residues of the terms
modulo eight are distinct, and for $d=7$ the last term is three
or seven modulo eight. Pairwise coprimality makes the maximum
$b=b_i$ unique.

Given $x<2^h$, let $U=2^h+d-1$. Generate all squarefree $b$
coprime to $d$ up to $\lfloor U^{1/3}\rfloor$ in each position
$i$. Above a chosen cutoff $B$ the code simply tests
\[
 1\le y\le\left\lfloor\sqrt{\lfloor U/b^3\rfloor}\right\rfloor,
 \qquad (y,d)=1,\qquad x=b^3y^2-(i-1)d .
\]
In all branches we enforce the endpoints, parity and congruence
conditions above. The test may visit a centre more than once.

\paragraph{The congruence for $b\le B$.}
Suppose another coefficient $b_j$ has an odd prime factor $p$.
Then $p<b$, $p\nmid bd$, and
\[
                      b^3 y^2\equiv (i-j)d\pmod{p^3}.
\]
Tabulate squares modulo $p$ and lift both roots when present
twice by Hensel's lemma, since $2b^3y$ is a unit at $p$.
We enumerate $y$ in the two residue classes in the same range
as before. The following choices ensure coverage.

For even $d$, use the least $j\ne i$ with
$r=(b+(j-i)d)\bmod 8\ne1$ in least nonnegative residues.
Indeed $b_j\equiv X_j\equiv r\pmod8$, so $b_j>1$ is odd
and $r<b$. For each possible prime $p$, the quotient $b_j/p$
is congruent to $pr$ modulo eight. We may therefore skip $p$
if $p((pr)\bmod8)\ge b$.

For $d=7$ and $i\ne2$ take $j=2$, since $X_2$ is odd and
cannot be a square. For $i=2$ try both other positions.
The only remaining possibility is $b_0=1$ and
$b_1\in\{1,2\}$. Two squares at distance seven are $9,16$,
whose next term is $23$. If $b_1=2$ the equation is
\[
               x=8t^2,\qquad x-7=z^2,\qquad z^2-8t^2=-7.
\]
For $t\ge3$, the pair $(3z-8t,3t-z)$ is a positive solution
with smaller second coordinate. Indeed $8t/3<z<3t$ follows
from the equation. Thus all positive solutions arise by
iterating $(z,t)\mapsto(3z+8t,z+3t)$ from $(1,1)$ and $(5,2)$.
The auxiliary script \texttt{pell.py} checks all 27 such pairs
with $x<2^{69}$. None gives a powerful $x+7$.

\paragraph{Checking the two remaining terms.}
For $b\le2048$, remove the prime powers below $b$ in each other
term, rejecting order one, and require the cofactor to be a square.
Every odd exponent would put its prime into the corresponding
$b_j<b$, which justifies the square test. Powers of two have
already passed the parity test and can be removed in full.

For $b>2048$, remove prime powers through $U^{1/5}$, rejecting
order one. Since at most four prime factors remain with
multiplicity, a powerful cofactor must be a square or cube,
including one. This test also suffices. The code can omit
primes dividing $d$. It uses an additional necessary test
after stripping two and the first 80 odd primes not dividing $d$.
If the current cofactor $N$ is powerful, $N=z^2w^3$ with
$\min(z,w)\le40000$ because $40000^5>2^{76}+10$.
For $w\le40000$ its quadratic classes must match those of
$w$ at twenty stripped primes. For $z\le40000$ its cubic classes
must match those of $z^2$ at twelve of these primes congruent
to one modulo three. Both lookup tables include every possible
small multiplier coprime to the twenty primes. The test only
rejects when both matches fail. Candidates that pass still
undergo the exact tests.

The program \texttt{better.cpp} uses unsigned 128-bit integers.
During lifting $b,p<2^{15}$ and the current root is below $p^2$,
so $b^3y^2<2^{105}$. In the main enumeration, products are
bounded by $U$. All square and cube roots are corrected using
the adjacent integer inequalities. For odd $p$, the least residue
of $Np^{-1}$ modulo $2^{128}$ is at most
$\lfloor(2^{128}-1)/p\rfloor$ exactly when $p\mid N$,
in which case it equals $N/p$.

\paragraph{Recorded visits.}
The last three columns count visits to the final pair test
in the respective coefficient ranges, before its internal
filters. Counts include repeated visits. Each row returned zero
progressions. The 27 supplementary Pell cases are separate.
\begin{center}
\small
\begin{tabular}{rrr|rrr}
\hline
$d$ & $h$ & $B$ & $b\le2048$ & $2048<b\le B$ & $b>B$\\
\hline
6 & 67 & 8192 & 18,782,819 & 889,658 & 79,307,133\\
7 & 69 & 8192 & 327,139,993 & 9,534,596 & 156,277,376\\
10 & 76 & 16384 & 2,141,251,319 & 97,604,188 & 1,149,171,768\\
\hline
\end{tabular}
\end{center}

\paragraph{Exclusion through ten.}
Theorems~\ref{h18:ap} and~\ref{h18:steps} imply
$d\ge6$, $d\notin\{8,9\}$ and $x<2^{34}d^{12.409}$.
For each pair $(d,h)$ in the table the exact inequality
$d^{12409}<2^{1000(h-34)}$ places the centre inside the search.
The three exclusions therefore give $d\ge11$.
\section{Two further steps and a reduction at two}
\label{sec:steps1112}
Eleven is the last odd step needed for the first bound. At twelve the common factor may instead be four, so a search restricted to primitive triples would miss a second interval.

Let $a=\gcd(x,d)$, $u=x/a$, $v=d/a$ and $Y_i=X_i/a$.
We apply the same test to $u$ with $v$ in place of $d$.
The range is $v<u<2^h$.

\paragraph{Step eleven.}
Here $a=1$, $4\mid x$ and $x\equiv0,11$ or $-11\pmod9$ by the
same divisibility arguments as for step seven. The last term
is three or seven modulo eight. For small $b$ and $i\ne2$,
we can again take $j=2$. If $i=2$, we try both other positions.
The exceptions would have $b_0=1$ and $b_1\in\{1,2\}$.
Two positive squares at distance eleven must be $25,36$
by factoring their difference, leaving the prime $47$.
If $b_1=2$ then $8\mid x$, which makes $x-11$ five modulo
eight and rules out a square. The program \texttt{eleven.cpp}
increases the multiplier limit to $45000$, using
$45000^5>2^{77}+10$.

\paragraph{Step twelve.}
A common factor of three would force $9\mid12$.
For odd $x$ we thus have $a=1$ and $v=12$.
For even $x$, powerfulness implies $4\mid x$, so $a=4$ and
$v=3$. In the latter case the $Y_i$ need to be powerful only
at odd primes, since $X_i=4Y_i$. In both cases $3\nmid Y_i$
and the odd prime supports of the $Y_i$ are disjoint.
Write uniquely
\[
     Y_i=2^{e_i} b_i^3 y_i^2,\qquad e_i\in\{0,1\},
     \qquad b_i\ \text{odd and squarefree}.
\]
Here $3\nmid b_i y_i$. For $v=12$, $e_i=0$ and $y_i$ is odd.
For $v=3$, $e_i$ records the parity of the order at two.

At least two $b_i$ exceed one. Otherwise, for $v=12$ two
odd squares differ by twelve or twenty-four. Twelve is
impossible modulo eight. Factoring a difference of twenty-four
gives $(1,25)$ or $(25,49)$, leaving a prime centre of $13$
or $37$. For $v=3$, the two terms with $b_i=1$ have equal
$e_i$ because their residues modulo three are nonzero and equal.
Two squares cannot differ by six. A difference of three
forces $1,4$, hence the only positive progression in this case
is $(1,4,7)$. Two doubled squares must differ by six,
forcing $(2,5,8)$. Both fail at an odd prime.

The largest $b=b_i$ is therefore unique. For $b\le B$ the
program \texttt{twelve.cpp} tries both other positions $j$
and all possible odd primes $p<b$ coprime to $6b$, lifting
\[
          2^{e_i} b^3 y_i^2\equiv (i-j)v\pmod{p^3}.
\]
An odd prime divisor of a second nonunit coefficient guarantees
coverage. For $b>B$ the direct enumeration uses
$2^{e_i}b^3 y_i^2\le2^h+v-1$. The tests on remaining terms
discard all powers of two and use the same odd prime checks
as before. The lifted products are below $2(2^{13})^9$.

\paragraph{Recorded visits and conclusion.}
The columns use the previous counting convention. We record
the reduced step $v$ to distinguish the two searches for $d=12$.
\begin{center}
\small
\begin{tabular}{rrrr|rrr}
\hline
$d$ & $v$ & $h$ & $B$ & $b\le2048$ & $2048<b\le B$ & $b>B$\\
\hline
11 & 11 & 77 & 16384 & 7,966,476,340 & 227,420,195 & 2,002,338,780\\
12 & 12 & 67 & 8192 & 65,721,044 & 1,777,402 & 79,307,133\\
12 & 3 & 67 & 8192 & 213,999,106 & 6,070,655 & 267,523,719\\
\hline
\end{tabular}
\end{center}

The three searches returned no progression in their respective ranges.
The refined bound from Theorem~\ref{h18:ap}
is $u<2^{34}\max\{v,\mathrm{rad}(d)^\gamma\}$ with
$\gamma<12.409$. Since $11^{12409}<2^{43000}$ and
$6^{12409}<2^{33000}$, this places the reduced centre in
the tested range for each row. The script \texttt{bounds.py}
checks these inequalities and the exceptional square pairs.
This completes the finite tests in Proposition~\ref{fronta}.
Combining the exclusions at $11$ and $12$ with those for smaller
steps gives $d\ge13$, proving Corollary~\ref{frontb}.

\section{A single relative comparison for the finite step problem}
\label{sec:step24}
The square of the reduced centre does more than double the
orders in the numerator. At two it also makes the logarithmic
coefficient of the pole parameter integral. We exploit this
when the reduced difference is even. For odd differences the
main change is a narrower interval of double readings. Together
the changes permit a second treatment of all the smaller steps,
including five, within a single comparison.

Suppose the least positive step satisfies $d<24$ and let
$a=\gcd(x,d)$, $u=x/a$, $v=d/a$. Each prime dividing $a$
divides all three terms to order at least two, so $a$ is
powerful. If $p^3\mid a$, division of all three terms by $p$
would give a smaller step. Hence $a\in\{1,4,9\}$. Conversely,
for a fixed such $a\mid d$, the reduced progression
\[
             u-v,\qquad u,\qquad u+v,\qquad (u,v)=1
\]
need only be powerful away from the primes of $a$. This is
also sufficient on multiplying back by $a$.

\subsection{The analytic input}
We reserve $v=d/a$ for the reduced step and $\mathfrak p$ for a
finite place over the rational prime $p$. Write $\nu$ for its
valuation in units of $\nu(p)=1$. The functions $o$ and constants
$R,\lambda$ below refer to the progression profile unless the gap
profile is explicitly specified.
The comparison used here follows the framework of
\cite[Theorem~10.2 and Lemma~10.3]{ASH9} and the choice of
a single quadratic embedding in \cite[Sections~3--5]{justin48}.
We change the intervals of double readings and state all
coefficients for this choice, including those for $d=24$.
Put
\[
 L=52/5,\qquad \alpha=13/5,\qquad \beta=9,\qquad
 o(z)=\one_{[1,L)}(z)+\one_{[\alpha,\beta)}(z).
\]
Thus $R=\int o(z)\,dz/z^2=551/468$ and the normalized mass
of the double interval is $\lambda=128/551$. Write
$R_2=R(1+2\lambda)$, $f(t)=t\log t$ with $f(0)=0$ and
$\Gamma=\gamma_{\rm Euler}+\log(2\pi)$.
Let $(l,h,i),(r,t,j)$ run independently over
$\{(1/L,1/\beta,1),(1/\beta,1/\alpha,2),(1/\alpha,1,1)\}$.
The scalar cost in this section is
\begin{align*}
 C&=\sum_{(l,h,i)}\tfrac{i^2}{2}\big[f(h)-f(l)-f(h-l)-(h-l)\Gamma\big]\\
 &\quad-\sum_{h\le r}\tfrac{ij}{2}\big[f(t-l)-f(r-l)-f(t-h)+f(r-h)\big],\\
 D_+&=\sum\tfrac{ij}{4}\big[f(h+t)-f(h+r)-f(l+t)+f(l+r)\big],\\
 S&=\sum\tfrac{ij}{2}\sum_{(p,q)\in\mathcal P}
       (\log p)\big[\min(h,t/q)-\max(l,r/q)\big]_+,\\
 \Phi&=\frac{C+D_++S}{2R}+\frac{R_2\log12}{8R},
 \qquad\mathcal P=\{(2,2),(2,4),(2,8),(3,3),(3,9)\}.
\end{align*}
The contact sum uses only $2$ and $3$ because $5,7$ are inert
in $\Q(\sqrt3)$ and their squares exceed $L$.
The different $(2\sqrt3)$ accounts for the final term in $\Phi$.

The same calculation applies to the gap profile of
Section~\ref{ap:input}. For that profile take $(L,\alpha,\beta)
=(11,12/5,48/5)$ and recompute $o,R,R_2,\lambda,C,D_+,S,\Phi$
by the preceding formulas. A possible contact at
$p=11$ has zero measure, since the last interval ends at $11$.

The specialization admits a uniform formulation. Let $o$
be any step function with values in $\{0,1,2\}$ on a finite
partition of $[1,11)$, extended by zero elsewhere, with
$R=\int o(z)\,dz/z^2>0$. Use $R_2=\int o(z)^2\,dz/z^2$.
In the formulas for $C,D_+,S$ take all nonzero pieces of
$o(1/t)$ in reciprocal frequency, with each triple giving the
left endpoint, right endpoint and order. The same set
$\mathcal P$ suffices, even if some pieces have disjoint
supports after a shift. In the following proposition ${\mathfrak p}$
denotes a place of the field of the marks. The direction of a
flag is defined over the smaller field, but the choice of that
direction may depend on the place of the larger field.

\begin{prop}[A relative comparison for step profiles]\label{hyp:step24}
Use \cite[Theorem~10.2 and Lemma~10.3]{ASH9}.
Put $F=\Q(\sqrt3)$ and $\zeta=\exp(\pi\mathrm i/6)$. Let
$E/\Q$ be finite Galois containing $F(\zeta)$ and the marks.
For ${\mathfrak p}\mid p$ let $n_{\mathfrak p}=[E_{\mathfrak p}:\Q_p]/[E:\Q]$ and normalize
$\nu_{\mathfrak p}(p)=1$, with $\nu_{\mathfrak p}(0)=+\infty$. At an embedding $\tau$ use the squared norm
\[
 \|(X,Z)\|_\tau^2=|X+\tau(\zeta) Z|^2+|X+\tau(\zeta^{-1}) Z|^2.
\]
For a projective point $P$ write $h(P)$ for the mean log norm of a representative minus
its finite contents in logarithmic units. Explicitly, if
$P=[X:Z]$ then
\[
 h(P)=\frac1{[E:\Q]}\sum_{\tau:E\hookrightarrow\C}
        \log\|(\tau X,\tau Z)\|_\tau
 -\sum_{p,\,\mathfrak p\mid p}n_{\mathfrak p}\log p\,
        \min\{\nu_{\mathfrak p}(X),\nu_{\mathfrak p}(Z)\}.
\]
The product formula removes dependence on the representative. Fix
$P\in\mathbb P^1(E)\setminus\mathbb P^1(F)$ and choose
$\alpha_{\mathfrak p}\in\mathbb P^1(F)$ with nonnegative finitely supported
weights $w_{\mathfrak p}$, requiring $h(\alpha_{\mathfrak p})=(\log2)/2$ whenever
$w_{\mathfrak p}>0$. For every profile $o$ just specified,
the relative pivot integral $V_{\mathfrak p}$ satisfies
\begin{equation}\label{eq:relative8}
 \sum_{p,{\mathfrak p}\mid p} n_{\mathfrak p}\log p\,
 \big(V_{\mathfrak p}(P)-w_{\mathfrak p}\log2\big)\le R\big(h(P)+\Phi\big).
\end{equation}
Here the single active embedding is the inclusion of $F$ in $E$.
The local quantity $V_{\mathfrak p}$ is the pivot integral
of \cite[(10.7)]{ASH9} before the scalar contact and different
corrections, in units of $\log p$.
\end{prop}
\begin{proof}
We give the specialization since changing the coefficient field
affects both the charge for a flag and the interaction of slots.
Write $e=[E:\Q]$, $H=\mathrm{Gal}(E/F)$. The metric has matrix
with diagonal entries $2$ and off-diagonal entries
$\tau(\sqrt3)$. It has determinant one and is compatible with
complex conjugation. The field $E$ is totally imaginary.
In the notation of \cite[Section~10.1]{ASH9} choose
\[
 a_g=b_g=\one_H(g)o,\qquad
 \Lambda_g=g^{-1}P,\quad g\Lambda_g=P\quad(g\in H).
\]
All complex conjugations fix $F$, so (10.3) of that reference
holds. Assign one class to all marked intervals of each active
automorphism, leaving unmarked pieces separate. This is allowed
by Definition~9.13 there. The clipping term in (10.4) vanishes.
For $g\in H$, reindexing the embeddings and finite places
preserves $h$ because the metric matrix depends only on the
restriction to $F$. No invariance of the choices of
$\alpha_{\mathfrak p}$ under $H$ is required. The same-automorphism
terms give $(e/2)C$, by (2.3) in reciprocal frequency. At
each embedding the active indices form $e/4$ reflected pairs.
The positive kernel $1/(2(z+z'))$ against $dz\,dz'/(zz')$
bounds each pair by $2D_+$, as in the proof of Theorem~10.5
there. Thus the right side of (10.5) there is at most
\[
                   Rh(P)/2+(C+D_+)/4 .
\]

At ${\mathfrak p}$ the weight of the cited theorem is $w_{\mathfrak p}\log p$.
The active lifts of the identity of $F$ evaluate $P$ and
the other lifts have order zero. This verifies (10.6), even
when $P$ has degree greater than one over $F$. Use the relative
frame in Section~10.2 there with only this one active embedding.
Let $V_{\mathfrak p}$ be its uncorrected pivot sum divided by $\log p$.
In the notation of (10.7) and (10.8), the local gain is
\[
 G_{\mathfrak p}^E=G_{\mathfrak p}^F=\tfrac12\left((\log p)V_{\mathfrak p}-
             \tfrac12 C_{\mathfrak p}^F-\tfrac14\delta_{\mathfrak p}^F R_2\right).
\]
Here $\delta_{\mathfrak p}^F$ is the log valuation of the local different of
$F$. Its weighted sum is $\tfrac12\log12$, since its orders
at $2,3$ in rational units are $1,1/2$.

To compute $C_{\mathfrak p}^F$, a pair of slots at separation $j>0$
has contact zero unless the residue degree divides $j$.
In a common component the contact in units of the higher
frequency is $(\log p)/e_p$, where $e_p$ is the ramification
index in $F$. This follows from (6.3) and (6.17) of \cite{ASH9}.
The primes $5,7$ are inert, so only $(p,p^j)\in\mathcal P$
contribute, with $e_p=2$. In reciprocal frequency the overlap
of intervals is $[l,h]\cap[r/p^j,t/p^j]$. This gives
$\sum_{\mathfrak p} n_{\mathfrak p} C_{\mathfrak p}^F=S$.
Consequently, doubling (10.5) and moving the two corrections
to the right adds $S/2+R_2\log(12)/8$. The flag term on the
left becomes $2w_{\mathfrak p}(\log p)h(\alpha_{\mathfrak p})$,
equal to $w_{\mathfrak p}(\log p)\log2$. These are precisely
the constants of \eqref{eq:relative8} for stable data.

For clarity we identify the actual local readings before treating
instability. Use $\mathcal A=W(\mathcal O_{\mathbb C_p^\flat})$,
$\mathcal S=\mathcal A\otimes_{\Z}\mathcal O_F$, a fixed embedding
$\iota_{\mathfrak p}:E\to\mathbb C_p$ at ${\mathfrak p}$ and
$\theta_i(a\otimes b)=\theta(\varphi^i a)\iota_{\mathfrak p}(b)$.
At base frequency $1\le z<p$ the slot $i$ has $o(p^i z)$
layers, each with weight $p^{-i}$. Sum the weighted pivots
and integrate against $dz/z^2$. Let $\xi_i$ be the generator
of $\ker\theta_i$ equal to one on the other components and
let $[t]_i$ be a Teichm\"uller lift of $t$ at slot $i$, using
compatible roots. Then for $\nu^{(j)}=\nu_{\mathfrak p}\circ\theta_j$, where
$\nu_{\mathfrak p}$ is extended to $\mathbb C_p$, one has in a common
component
\begin{equation}\label{g18:rule}
 \nu^{(j)}(\xi_i)=r\min(1,p^{j-i})\quad(i\ne j),\qquad
 \nu^{(j)}([t]_i)=p^{j-i}\nu_{\mathfrak p}(t),\qquad r=1/e_p .
\end{equation}
The first formula undoes the scaling by $p^{-j}$ in (6.3).
The second follows from Frobenius on the tilt. In particular
$r=1/2$ at both primes used for simultaneous readings.

Use a local unimodular basis over $F$ with first row
spanning the flag, and let $(r_1,r_2)$ denote the coordinates
of a primitive marked row in this basis. At weight zero
the basis may be chosen freely. Put $X_1=T_{zw_{\mathfrak p}/2}c_1$, $X_2=T_{-zw_{\mathfrak p}/2}c_2$,
where $c_1,c_2\in\mathcal S$ and $T_b$ denotes a Teichm\"uller
bracket of valuation $b$ at slot zero. Work first with shifts
in the value group and take reciprocal brackets for opposite
shifts. Inverses here are taken in the local thickening after
inverting $p$. A bracket with nonzero evaluation is a unit
there because the reduction kernel is nilpotent. The free
inputs $c_1,c_2$ remain integral. For the $j$th layer,
numbered from zero, evaluate
\[
  \theta_i\left(
   \frac{\widetilde r_1 X_1+\widetilde r_2 X_2}{\xi_i^j}
          \right)
\]
on the kernel of previous requests. Here
$\widetilde r_1,\widetilde r_2$ are the unique algebraic lifts
to the local thickening at $i$ after inverting $p$. Earlier layers at slot $i$
make the division possible in the thickening modulo $\xi_i^{j+1}$
after inverting $p$. In our charts $r_1$ is a unit. Rescaling
by its inverse preserves the first pivot and the second on
its kernel. Write the normalized row as $(1,t)$. Modulo
$\xi_i^2$ after inverting $p$ its algebraic lift satisfies
\[
 \widetilde t=[t]_i+\xi_i Z,\qquad
 \theta_i Z=\partial_Ft.
\]
Existence and uniqueness follow by the simple-root lift of
\cite[Sections~2.2 and 10.2]{ASH9}. Basis changes over the
local coefficient field use the second factor and therefore
commute with the lift. Substitution into the layer map gives
exactly
\[
 \theta_i X_1+t\theta_i X_2,\qquad
 \theta_i\big((X_1+[t]_iX_2)/\xi_i\big)
              +(\partial_Ft)\theta_i X_2,
\]
the second on the kernel of the first. In each case take the
minimum valuation on the kernel of all preceding requests.
Lemma~10.3 of \cite{ASH9} allows any interleaving preserving
layer order and passage to real shifts by continuity.

It remains to remove stability. Write $B_o=\int o(z)\,dz/z$,
$W=\sum_{\mathfrak p} n_{\mathfrak p} w_{\mathfrak p}\log p$ with $p$ below ${\mathfrak p}$. The total
marked mass $R/2$ is equally distributed among $[F(P):F]\ge2$
points, disjoint from the flags. Thus any violation of (10.1)
must occur at a flag $\alpha$ of mass $W_1$ with
$2W_1-W>R/2$. At its places test the column corresponding to
the second basis coordinate. Its pairing has valuation equal
to that of the determinant of primitive rows for $P,\alpha$.
Elsewhere test a column with unit pairing. In either case
multiply by one generator for each prior request. The factors at the same slot cancel in the layer map, so that
derivatives of the row do not enter this test. For two different
slots, $i<j$ in a common component, the discounted cost of the
later request in the reading order is $p^{-j}/e_p$ in either
order. Indeed $p^{-i}p^{i-j}=p^{-j}$. Summing over layer pairs,
integrating and restoring $\log p$ gives precisely $S$.
The product formula for the nonzero determinant bounds the sum
of contacts in logarithmic units by $h(P)+h(\alpha)$, since
all finite contacts are nonnegative and the archimedean metrics
have determinant one. The contribution of the shifts is at most
$-(2W_1-W)B_o/2$, as the second basis coordinate has negative
shift. This proves, as in \cite[Lemma~5]{justin48},
\[
 \sum_{p,{\mathfrak p}\mid p}n_{\mathfrak p}\log p\,(V_{\mathfrak p}-w_{\mathfrak p}\log2)-Rh(P)
 \le(R/2-W)\log2+S-(2W_1-W)B_o/2<S-RB_o/4 .
\]
To conclude for every profile, we use the coordinate test of
\cite[Lemma~5]{justin48}. In the stable calculation alone
replace the metric by the identity, take $P=[0:1]$ and use
$\alpha=[1:0]$ at one finite place with weight chosen so that
$n_{\mathfrak p}w_{\mathfrak p}\log p=R/2$. The two lines each
have half the mass and height zero. The stable calculation
allowed rational marks and used the flag height only in its
final substitution. With the unaltered height term it now gives
\[
 \sum_{\mathfrak p} n_{\mathfrak p}(\log p)V_{\mathfrak p}
 \le R\Phi .
\]
Only the second input is read. Before any request the permitted
second inputs are exactly the multiples of the product of the
earlier generators, one per layer. Indeed the shift factor
evaluates to a nonzero scalar. After division by earlier factors
at the same slot, the other generators still have nonzero
evaluation. Thus a vanishing forces divisibility of the remaining
input by the current generator, proving the assertion by induction.
Taking the remaining input equal to one realizes the minimum.
The contact cost is therefore exactly $S$, and the negative
shift contributes $-(R/2)B_o/2$. The same equality holds for
a real weight by continuity in the shift. This proves
$S-RB_o/4\le R\Phi$, completing the unstable case.
\end{proof}

For the two profiles used here \path{transfer.py} also checks
the following strict margins by rational logarithm enclosures.
The proof above applies regardless of whether these margins
are strict.
\[
\begin{array}{c|cc}
 (L,\alpha,\beta)&\text{upper bound for }\Phi&\text{lower bound for }R\Phi-S+RB_o/4\\\hline
 (52/5,13/5,9)&.138871169&.51821\\
 (11,12/5,48/5)&.145624&.55799
\end{array}
\]
The comparison allows gaps in the support and any number of
pieces. The local savings depend on the orders in the occupied
slots. They must be checked again for a different profile.

\subsection{Local calculations for the square identity}\label{sec:local4}
We now derive the local bounds used for the table of heights.
There are two stages. The first bounds the coefficient of a
single mark in a suitable chart. The second uses simultaneous
vanishings to improve the sum of the readings. In the step problem
$A=u^2$, $B=u^2-v^2$ with $u=x/a$, $v=d/a$. To use the same
calculation for signed gaps in Appendix~\ref{sec:bothgap}, allow
any distinct coprime positive $A,B$. In both cases write
$C_0=A-B$, $y=A/C_0$, $T=U^{12}$ and
\[
 f(U)=C_0(T-1)(T-9)^3+64AT^3,\qquad
 P_U=[\zeta-\zeta^{-1}U:U-1].
\]
The marks are the roots of $f$ in these coordinates, and the
targets are $P_\omega$ with $\omega^{12}=1$. We use the
quartic construction of \cite[Sections~8--9]{Hotta9} in
the split coordinates of \cite[Section~15]{g18:emw}.
The identity
\[
 (T-1)(T-9)^3+64T^3=(T^2+18T-27)^2
\]
and the derivative $(T-9)^2(T^2+18T-27)/T^4$ of
$(T-1)(T-9)^3/T^3$ show that all forty-eight roots are simple
since $y\ne0,1$. The coordinate change has unit determinant
$\zeta-\zeta^{-1}=\mathrm i$. Conjugation sends the parameter
to $1/\bar U$, so the targets lie in $\mathbb P^1(F)$.
Their squared norms are two and their finite contents vanish.

\paragraph{Coefficient conventions.}
For the absolute generator $\xi=p-[p]$ write
$\partial t=\theta((\widetilde t-[t])/\xi)$ and
$\mathcal L(t)=\partial t/t$ for $t\ne0$. For nonzero $s,t$ we have
$\mathcal L(st)\equiv\mathcal L(s)+\mathcal L(t)$ modulo
integral terms. For compatible choices of roots this follows
by multiplying the lifts modulo $\xi^2$. Changing a choice
multiplies the bracket by a unit evaluating to one. Subtracting
one leaves an integral multiple of $\xi$, hence changes the
logarithmic coefficient by an integral term. Ordinary addition and multiplication have
integral errors on integral arguments since the relation
between brackets has zero evaluation and is divisible by $\xi$.
In particular for integral $s,t$ the difference
$\partial(s+t)-\partial s-\partial t$ is integral. A separable
residue equation gives integral coefficients on unramified
integers by the unit derivative of the defining polynomial. In a tame extension of index $e_0$,
expansion over the unramified integers in powers of
$p^{1/e_0}$ gives $\nu(\partial t)\ge 1/e_0-1$ for integral
$t$, since $e_0\mathcal L(p^{1/e_0})=\mathcal L(p)$ modulo
integral terms and $\nu(\mathcal L(p))\ge-1$.
In a local field of absolute ramification index $e_0$,
\begin{equation}\label{g18:ram}
 \nu(\mathcal L(x))\ge-1-v_p(e_0),\qquad x\ne0.
\end{equation}
Indeed, for a uniformizer $\pi$ with Eisenstein equation
$P(\pi)=0$ over the unramified subfield, nonzero summands in
$P'(\pi)$ have distinct fractional parts of valuations. The
term of highest degree bounds $\nu(P'(\pi))$ above by
$v_p(e_0)+1-1/e_0$. Differentiating the equation modulo integral
errors gives $\nu(\partial\pi)\ge-\nu(P'(\pi))$.
The expansion of a unit in powers of $\pi$ gives the same lower
bound for its derivative. Separating off powers of $\pi$ now
gives \eqref{g18:ram}.

At a relative slot the absolute kernel generator equals the
relative generator times a factor of evaluated valuation
$\delta_2=1,\delta_3=1/2,\delta_p=0$ otherwise
\cite[(9.5) and the proof of Lemma~10.3]{ASH9}.
Indeed both frames evaluate the same compatible roots for
brackets and the algebraic lifts agree by uniqueness. Subtracting
the bracket from the lift in both thickenings shows that the
relative coefficient is the absolute coefficient multiplied by
this evaluated factor. Choose
$\xi_i=\varphi^{-i}\xi_0$ and $[t]_i=\varphi^{-i}[t]_0$,
with Frobenius acting on the Witt factor. Then
$\theta_i\varphi^{-i}=\theta_0$ for our single embedding.
Uniqueness carries the algebraic lift at zero to the lift at
$i$. Thus for a fixed chart the same coefficient depth is
valid simultaneously at every active slot. Here $F_{\mathfrak p}$ denotes the completion
of $F$ under the chosen local embedding.
The basis $1,\zeta$ over $F$ has discriminant $-1$, so the
coordinate matrix is unramified over the local coefficient field.
The same holds for the roots of unity used as targets. A unit
denominator and integral chart coefficients unramified over $F_{\mathfrak p}$
preserve all nonpositive bounds on the relative coefficient.
Indeed integral unramified elements have integral coefficient
by the simple-root equation, and differentiation of a quotient
by a unit preserves the bound. Thus for $U_*$ the integral
choice of $U$ or $1/U$ it suffices to take
\[
                 D=[-\nu(\partial U_*)-\delta_p]_+ .
\]
For a coordinate unramified over $F_{\mathfrak p}$ of valuation $c>0$ at a
ramified prime, the lower bound $c-1/2$ holds on its relative
coefficient. Factor the coordinate into an integral power of
a uniformizer of $F_{\mathfrak p}$ and an unramified unit. The uniformizer
has an integral lift in the coefficient factor, so its relative
coefficient is integral. Division by it loses at most $1/2$
in the logarithmic coefficient. This proves the claim.

In this subsection $m=v_p(A)$, $n=v_p(B)$ and
$\ell=v_p(|C_0|)$, which equals $2v_p(v)$ for the step problem. At $p\ge5$ the nonzero branch differences
and the indices are units. Indeed the quadratic $T^2+18T-27$
has discriminant $432$ and values $-27,-8,216$ at $0,1,9$.
Thus its two roots remain distinct and avoid those three
values, and adjoining twelfth roots of units is unramified.
In an unramified chart the local
parameter has the form $z^a h(z)$, with $h(0)$ a unit and
$p\nmid a$. If its rational value has depth $b>0$, then
\[
 \nu z=b/a,\qquad
 \nu\big((a+zh'(z)/h(z))\mathcal L(z)\big)\ge-1,
 \qquad \nu(\partial z)\ge b/a-1.
\]
Indeed the middle expression is the valuation of the logarithmic
coefficient of the rational parameter modulo integral errors.
The multiplier is a unit. The indices over zero are one and
three, over one they are two, and over infinity they are
twelve and thirty-six. Away from the three branch values the
roots are unramified. Thus each centre of index $a$ gives
$a$ marks with total loss at most $\lambda(a-b)_+$ at zero
weight. For a simple centre $\omega$ over zero use the flag
$P_\omega$. The coordinate $t$ relative to this flag is
$(U-\omega)$ times a rational function with integral unramified
coefficients and unit numerator and denominator. Applying
the unit-multiplier argument directly in the flag coordinate
gives $\nu(\partial_F t)\ge m-1$.

\begin{lem}[A dyadic pole of even order]\label{lem:squarepole}
Use $\nu(2)=1$, $A=u^2$, $B=u^2-v^2$ and $y=A/v^2$.
For $\ell=2v_2(v)$ equal to $2$ or $4$, every mark of
the degree-$48$ fibre has dyadic contact $(6-\ell)/16$
with a nearest target and relative first-coefficient
valuation at least $-1$.
\end{lem}
\begin{proof}
Write $T=U^{12}$ and $V=T-1$. The fibre equation is
\[
       y=-\frac{V(V-8)^3}{64(1+V)^3}.
\]
Reduction gives $\nu(T)=0$ and
$\nu(V)=\nu(V-8)=t=(6-\ell)/4$. Indeed the equation with
denominators cleared is monic in $T$ with unit constant
and reduction $(T-1)^4$. A depth of at least three for $V$
is incompatible with the displayed identity. The four
twelfth roots in the residue class of $U$ have mutual
distances of valuation at least $1/2$. Since $t<2$, all
four contacts equal $t/4$.

Use the absolute logarithmic coefficient $\mathcal L$ defined above. The coefficients of
$y$ and $64$ are logarithmically integral, since their
orders are even and $\nu(\mathcal L(2))\ge-1$.
Factor $(V-8)^3=V^3(1-8/V)^3$ before differentiating.
The term involving $\mathcal L(8)$ is integral because
$\nu(8/V)=3-t>1$. The two factors $1-8/V$ and $1+V$
are units, so the errors of the additive rules are integral.
It follows that
\[
       \frac{V^2+20V-8}{(V-8)(1+V)}\,\mathcal L(V)
           \in\mathcal O .
\]
The numerator has valuation $2t$ and the denominator
valuation $t$. Therefore $\nu(\partial V)\ge0$, and the
same holds for $T$. Passing to $U$ loses at most two.
The relative generator restores one because $\delta_2=1$. The chart has
unit determinant and a unit denominator, giving the claim.
\end{proof}

\smallskip\noindent\emph{The dyadic place.}
Set $V=T-1$, $t_0=\nu V$. For $\ell=0$ all $T$ are units by
reduction, and $m$ or $n$ is positive. If $m\le6$, then
$t_0=\nu(V-8)=(6+m)/4$, as unequal valuations with smaller
value three would give $\nu V+3\nu(V-8)>12$.
For $1\le\ell<6$ divide the quartic by $C_0$ and use the same
argument with $-\ell$ in place of $m$.

In the residue class of $U$ there are four twelfth roots of
unity, at pairwise distances of valuations $1/2$ or $1$.
A nearest one gives contact $c$ equal to the valuation of the
difference since the coordinate determinant is a unit. The sum of
the four depths is $t_0$. If $c\le1/2$ all depths equal $c$.
For $1/2<c\le1$ there are two depths $c$ and two depths $1/2$.
A larger $c$ would give $t_0>3$. Thus for the range $t_0\le3$
\[
 c=\begin{cases}t_0/4&t_0\le2,\\ (t_0-1)/2&2\le t_0\le3.\end{cases}
\]
A complementary local row gives a unit denominator in the chart.

For $1\le m\le6$, logarithmically differentiate
$y=-V^4(1-8/V)^3/(64(1+V)^3)$. The multiplier of
$\mathcal L(V)$ is
\[
 \frac{V^2+20V-8}{V(1-8/V)(1+V)} .
\]
The other terms have valuations at least $-1$ by the integral rules above. The numerator has
valuation three, giving $\nu\mathcal L(V)\ge t_0-4$.
For $m=1,2$, passage to $T=1+V$, division by $12$ for
$U$ and addition of $\delta_2$ give $D=3/2,1$, respectively.
For $3\le m\le6$ choose the sign of $U^6$ with
$Z=\pm U^6-1$ of depth $t_0-1>1$. Indeed the two factors of
$T-1$ differ by two, so the smaller depth is one.
In $V=2Z(1+Z/2)$ the logarithmic multiplier
$2(1+Z)/(2+Z)$ is a unit. The remaining terms have valuation
at least $-1$, so $\nu\mathcal L(Z)\ge t_0-4$.
The derivative of $1+Z$ is therefore bounded below by
$\min(0,2t_0-5)$. Passing to $U$ costs one, restored by
$\delta_2$. We take $D=[5-2t_0]_+$.

For $m\ge7$ one $T$ has $\nu V=m-3$ and is rational locally.
Indeed substituting $V=2^{m-3}z$ into $V(V-8)^3+64y(1+V)^3=0$
and dividing by $2^{m+6}$ leaves a simple unit root modulo two.
The other roots have $\nu V=3$, $\nu(T-9)=1+m/3>3$, by
the valuation identity and uniqueness of that simple root.
At them put $Z'=T-9$. The expression
$y=-(8+Z')Z'^3/(64(9+Z')^3)$ has multiplier
$3+Z'/(8+Z')-3Z'/(9+Z')$ of valuation zero.
After factoring out eight from $8+Z'$ all other logarithmic
terms have valuation at least $-1$. Thus
$\nu\mathcal L(Z'),\nu\mathcal L(V)\ge-1$. The signed sixth
power argument just used gives $D=0$, and the contact formula
gives $c=1$. At the simple root the substitution
$U=1+2^{m-5}z$ followed by division of $U^{12}-T$ by
$2^{m-3}$ gives a simple linear reduction. The terms of degree
two and higher vanish in the reduction, using
$v_2\binom{12}{2}=1$ and $m-5\ge2$.
All twelve roots are obtained by multiplying a rational local
root by twelfth roots of unity. The flag coordinates are
unramified over $F_{\mathfrak p}$ with contact $m-5$, so their coefficient depth is at least $m-5-1/2$.

When $n\ge1$, $t_0=3/2$. To allow $n=1$ as well as powerful
$B$, use $Z_0=V^2/8+5V/2-1$ so $Z_0^2=(1-y)T^3$.
Its depth is $n/2$. The integral sum defining $Z_0$ and the
logarithmic derivative of its square give multiplier
$V^2/4+5V/2-3Z_0V/(2T)$ on $\mathcal L(V)$.
The three valuations are $1,1/2,1/2+n/2$.
The other terms have valuation at least $\min(-1,n/2-2)$
by the product rule and the factor $Z_0/2$ on the logarithmic
side. Hence $\nu(\partial V)\ge\min(0,n/2-1)$. Division by
$12$ and transfer give $D=3/2$ for $n=1$ and $D=1$ otherwise.

At a pole with $1\le\ell<6$ the multiplier displayed for
$\mathcal L(V)$ has valuation $t_0$, since $2t_0<3$.
Consequently $\nu(\partial V)\ge-1$ and $D=2$ suffices.
At $\ell=6$ the reduced polynomial $T^4+T^3+1$ is separable
and again $D=2$ suffices. When $\ell>6$ the valuations of $T$
are $6-\ell$ once and $(\ell-6)/3$ three times. Indeed there
can be no unit root and the two valuations follow by dominance,
with multiplicities fixed by the unit product. The multiplier
$T/(T-1)+3T/(T-9)-3$ is a unit, as seen directly at a small
root and after factoring $T$ out of both differences at a large
root. Thus $\nu\mathcal L(T)\ge-1$ and for $j=12,36$ on the
respective groups of $j$ roots we can take
\[
 D=[2-(\ell-6)/j]_+\le
 \begin{cases}3/2+(12-\ell)_+/12&j=12,\\
 7/6+(36-\ell)_+/36&j=36.\end{cases}
\]
This includes $\ell=6$. Here choose a weight-zero chart of
exact contact zero. The reductions of the three distinct
twelfth-root residue directions remain distinct by the unit
determinant. Choose a flag direction different from that of
the marked point and a complementary row avoiding both.

\smallskip\noindent\emph{The ternary place.}
At zero weight take an integral chart with a unit coordinate
for the denominator. No exact contact is needed in the
ternary savings since the vanishing of a first layer forces
the first input to have at least the depth of the second.
Write $y=(1-T)(1-9/T)^3/64$.
For $m>0$ there is a rational local simple root near one with
$\nu(T-1)=m$ by Hensel's lemma. The other three satisfy
$T=9(1+Z)$, $\nu Z=m/3$, by the equation. Indeed a valuation
strictly between zero and two would give residue $y=1$, and a
valuation greater than two would give a pole. At these roots
the logarithmic multiplier of $Z$ is
$3-3Z/(1+Z)-9Z/(1-9(1+Z))$, of valuation one.
It follows that $\nu\mathcal L(Z)\ge-2$ and
$\nu\mathcal L(T)\ge\min(-1,m/3-2)$.
Adding $\nu U=1/6$, subtracting one for division by $12$ and
adding $\delta_3$ gives $D=2,5/3,4/3$ for $m=1,2,\ge3$.
The simple unit root permits $D=1/2$ for $m=1$. For $m\ge2$
substituting $U=1+3^{m-1}z$ and dividing $U^{12}-T$ by
$3^m$ gives a linear reduction with unit slope. At $m=2$ use
$3\mid\binom{12}{2}$ for the quadratic term.
Thus all twelve coordinates are unramified over $F_{\mathfrak p}$ with
contact $m-1$, giving coefficient depth at least $m-1-1/2$.

If $m=n=\ell=0$, then $y\equiv-1\bmod 3$.
The unique simple unit root reducing to $-1$ permits $D=1/2$.
The others have $T=9W$ with $W,W-1$ units. The multiplier of
$\mathcal L(W)$ is $3/(W-1)-9W/(1-9W)$ of valuation one.
As $y$ is a rational unit, $\nu\mathcal L(W)\ge-1$, giving
$D=4/3$ on these roots.

For $n\ge1$ all $T$ reduce to zero by the square identity
\[
 1-y=(T^2+18T-27)^2/(64T^3).
\]
Set $t_1=\nu T$. For $t_1<3/2$ we get $n=t_1$, and for
$t_1>3/2$ we get $n=6-3t_1$. At equality $n\ge3/2$.
If $n\ge2$ then $t_1=3/2$ throughout. The local field of $T$
has even ramification index at most four and is tame. Adjoining
$\sqrt{27}$ does not change the index since the valuation of
$27$ in the integer normalization is even and a square root of a
unit is unramified at three. Apply the tame unit bound of
the coefficient calculation above to $T/\sqrt{27}$, whose absolute
coefficient has valuation at least $-3/4$. Since
$2\mathcal L(\sqrt{27})=3\mathcal L(3)$ modulo integral terms,
we obtain $\nu\mathcal L(T)\ge-3/4$.
Now $\nu U=1/8$ gives $D=9/8$.

If $n=1$ the valuations are $1$ once and $5/3$ three times
by the preceding alternatives and their sum six. At the first
use $64(1-y)=T(1+18/T-27/T^2)^2$, with both corrections
of positive valuation. The unit logarithmic multiplier gives
$\nu\mathcal L(T)\ge-1$. At the others factor out $-27$
and put $z_1=T^2/27$, $z_2=2T/3$, of valuations $1/3,2/3$.
The multiplier $-3-2(2z_1+z_2)/(1-z_1-z_2)$ has valuation $1/3$,
so $\nu\mathcal L(T)\ge-4/3$. Passing to $U$ and the relative
frame gives $D=17/12,61/36$.

Finally at a pole, the reciprocal equation for $1/y$ has a
simple zero at $1/T=0$, giving one rational local root of
valuation $-\ell$. The other three roots have valuation
$2+\ell/3$ by the defining equation and degree at most three.
By \eqref{g18:ram} their logarithmic bounds are respectively
$-1,-2$. Thus the relative values of $D$ are bounded by
\[
 [3/2-\ell/12]_+\le1/2+(12-\ell)_+/12,\qquad
 [5/2-(2+\ell/3)/12]_+\le4/3+(36-\ell)_+/36 .
\]

\subsection{Simultaneous readings for the progression profile}\label{sec:read4}
On ramified slots the isolated first coefficients above can
be negative. We need a saving from requiring earlier readings
to vanish in the same column. The argument extends the joint
tests in \cite[Lemmas~6--8]{justin48} by propagating both
coordinate bounds before every request.
The dyadic gain used below comes from a finite recursion. Even
when the absolute contacts are known, the column valuations
after a vanishing can carry more information than the separate
lower bounds for the two coordinates. The following construction
propagates that information and gives a lower bound for a
prescribed order of readings. It works with arbitrary finite
lists of first and second layers in a single component with
\eqref{g18:rule}, allowing any positive $r$ for which that rule holds.

\begin{lem}[Propagation between arbitrary slots]\label{g18:prop}
Suppose $X$ is an integral input with $\nu^{(i)}(X)\ge x_i\ge0$ on
a finite set of slots. Put $a_{ih}=p^{i-h}$,
$b_{ih}=r\min(1,a_{ih})$ and define recursively
\[
 P_j(x)=\max\left(\{x_j\}\cup
 \left\{\min(a_{jh}x_h,b_{jh}+P_j(z^{(h)})):
                  h\ne j,\ x_h>0\right\}\right),
\]
where $z^{(h)}_h=z^{(h)}_j=0$ and
$z^{(h)}_i=[\min(x_i,a_{ih}x_h)-b_{ih}]_+$ at every other
index. Then $\nu^{(j)}(X)\ge P_j(x)$.
\end{lem}
\begin{proof}
The number of positive off-target bounds decreases at each call.
If there are none, the assertion is the given bound. Otherwise
subtract $[\theta_h X]_h$ and divide by $\xi_h$, obtaining an
integral input $Z$. At the other slots its valuations are at
least $z^{(h)}_i$ by \eqref{g18:rule}. Induction gives
$\nu^{(j)}(Z)\ge P_j(z^{(h)})$. Substitute in
$X=[\theta_h X]_h+\xi_h Z$ and take the largest of the resulting
lower bounds and the original bound.
\end{proof}

For zero weight write the two column entries as $X_1,X_2$.
Assume the flag coordinate satisfies $\nu(t)=c$ exactly with
$c\ge0$, and $e=(-\nu(\partial_Ft))_+\le D$. We set $e=0$
when the coefficient vanishes. A word of orders $j_i=1,2$
is read according to a sequence in which $i$ occurs $j_i$ times.
Its first occurrence requests the value (layer zero) and
its second occurrence requests the first coefficient (layer one).

\begin{lem}[A certificate for a fixed reading sequence]\label{g18:word}
Suppose $0\le a\le e\le b\le D$. The following rule returns a
lower bound for the saving over the isolated sum
$-D\sum_{j_i=2}p^{-i}$.
At each request let $s_i$ be the number of preceding occurrences
of $i$. Start two arrays with
\[
 (x_i,y_i)=
 \begin{cases}
 (0,0)&s_i=0,\\
 (c,0)&s_i=1,\\
 (c+a,a)&s_i=2 .
 \end{cases}
\]
Replace the arrays simultaneously by $(P_i(x),P_i(y))_i$, then
at every $s_i>0$ replace the pair simultaneously by
\[
             (\max(x_i,c+y_i),\ \max(y_i,x_i-c)).
\]
Repeat this pair of operations any finite number of times.
For a first request at $i$ add $p^{-i}\min(x_i,c+y_i)$.
For a second request form
\[
 z_h=\begin{cases}
 [y_h+\min(1,p^{h-i})(c-r)]_+&s_h>0,\ h\ne i,\\
 0&\text{otherwise},
 \end{cases}
\]
and add $p^{-i}\big(D-b+\min(P_i(z)+a,y_i)\big)$.
The sum over requests is a certified saving.
\end{lem}
\begin{proof}
A vanished first layer imposes
$\nu^{(i)}(X_1)=c+\nu^{(i)}(X_2)$, including simultaneous zeros. In its
kernel $Z=(X_1+[t]_iX_2)/\xi_i$ is integral and the next
reading equals $\theta_i Z+(\partial_Ft)\theta_i X_2$.
If this also vanishes, integrality forces $\nu^{(i)}(X_2)\ge e$.
This proves the initial bounds. Lemma~\ref{g18:prop} and the
equality after the first vanishing justify every replacement.

For a first request the valuation bound follows by addition.
For a second request, at another slot $h$ with first reading zero,
\[
 \theta_h(\xi_i)\theta_h Z=
                  (\theta_h[t]_i-t)\theta_h X_2 .
\]
Thus $\nu^{(h)}(Z)\ge z_h$ and the second pivot is at least
$\min(P_i(z),y_i-e)$. Relative to $-D$ the saving is at least
$D-e+\min(P_i(z)+e,y_i)$, which dominates the stated expression.
Each lower bound applies on the kernel of the entire preceding
sequence, so there is no double counting.
\end{proof}

\begin{cor}[An exact check over all coefficient depths]\label{ap:affine}
Fix a word, its reading order, the number of propagation rounds,
and rational $c,r,D$ as in Lemma~\ref{g18:word}. With $a=b=e$
the certified saving is a continuous piecewise affine function
of $e\in[0,D]$ with rational breakpoints. Its minimum is attained
at an endpoint of one of these pieces.
\end{cor}
\begin{proof}
In Lemma~\ref{g18:prop} let the auxiliary index $h$ run over
all still unused indices other than $j$. A zero bound adds
only the candidate zero. Once an index is used, its new bound
is zero and remains zero in every descendant, so it can be
deleted. This expresses the recursion as a finite tree independent
of $e$. Every initial value is affine. Propagation and the
two coordinate updates use addition, rational scaling, minima
and maxima. With $a=b=e$ the second gain before discounting
is $D+\min(P_i(z),y_i-e)$, of the same form.
These operations preserve the asserted class of functions.
On each common affine interval of two inputs, a minimum or
maximum can add at most one interior breakpoint, obtained by
equating the two affine functions unless they coincide.
The endpoint assertion follows by linearity.
\end{proof}

For a direct verification, start at the left endpoint and carry
the value and right slope of each intermediate expression.
At a tie compare right slopes. Stop the interval at the earliest
strictly positive crossing of any compared pair, or at $D$.
Recomputing at that endpoint covers the whole interval by
the finite subdivision in Corollary~\ref{ap:affine}. This
gives a second check on the savings obtained by interval
bounds, with no choice of mesh.

At $p=3$ we need the words $121,12,22$. Put $e=(-\nu(\partial_Ft))_+$.
For any upper bound $D\ge1/2$ on $e$, the respective savings
are at least $\min(D/3,2/9),1/6,1/3$. To see this, first read
a double slot twice. Each coordinate then has
depth at least $e$ there. At the next slot the first layer
saves $\min(1/2,3e)$ and the second, if present, saves
$\min(1/2,e)$ over $-e$. A preceding single slot saves
$\min(1/2,e)/3$. After discounting these gains and adding
$(D-e)\sum_{j_i=2}3^{-i}$, the functions of $e$ are concave.
For example, in the word $121$ the discounted expression is
\[
 (D-e)/3+\min(1/2,e)/3+\min(1/2,3e)/9 .
\]
It has endpoint values $D/3$ and $2/9$. For $12$ omit the
last term. For $22$ read the lower double slot first, giving
$4(D-e)/3+(\min(1/2,3e)+\min(1/2,e))/3$.
Their endpoint minima give the stated bounds.

For a positive shift difference $x=p^izw_{\mathfrak p}$ at slot $i$
with contact $c>0$ the isolated first
pivot is $a=\min(x/2,c-x/2)$. Indeed, in unshifted input
coordinates the two first-layer multipliers are the brackets
$\beta_1=T_{x/(2p^i)}$ and $\beta_2=[t]_i T_{-x/(2p^i)}$
at slot $i$. With $g$ the index of smaller evaluated valuation
and $h$ the other, $\beta_h/\beta_g$ is integral by
multiplicativity. The kernel is generated by
$\xi_i e_g$ and $e_h-(\beta_h/\beta_g)e_g$ where $e_j$
are the coordinate vectors. In the second layer the first
generator gives valuation $a$, while the bracket terms of
the second cancel identically. The remaining term has valuation
$\nu(\partial_F t)-a$, since the opposite shifts cancel in
the product. Thus if $\nu(\partial_F t)\ge cd$ the
single and double lower bounds are
$cI_1(x/c;1,d)$ and $cI_2(x/c;1,d)$.
We will use the following extra amounts on twelve marks at
a ramified prime, as in \cite[Lemma 6]{justin48}.
Suppose $c=\nu(t)\ge1$, $\nu(\partial_Ft)\ge c-1/2$.
Use the first two slots, the lower of order one and the upper
at $z\in[2,4)$ for $p=2$ or $[3,6)$ for $p=3$. Set $x=cz/6$.
The lower kernel forces depth at least $c-x/p$ on the first
unshifted input. Its depth at the upper slot is at least $1/2$
since $p(c-x/p)\ge1/2$. The first pivot improves by at least
$\min(1/2,c-x)$ over $x/2$. If this is the only upper layer,
then $z<13/5$, so $c-x\ge1/2$.
If the upper slot is double, vanishing there forces the second
input to depth at least $[1/2-c+x]_+$. After eliminating using
the first column, the quotient term has valuation at least $x/2$
and the coefficient term has valuation at least
$c-1/2-x/2+[1/2-c+x]_+\ge x/2$.
The joint upper contribution is therefore at least
$x+\min(1/2,c-x)=I_2(x;c,c-1/2)+1/2$.
The second slot at $3$ is always double on the stated range.

Integrating the extra
$1/2$ on each upper interval over twelve marks gives
\[
 J_2=\frac6R(1/2-1/4),\qquad J_3=\frac6R(1/3-1/6).
\]

\subsection{Height intervals for each step}
The preceding estimates depend only on the local orders.
The step determines the possible pole orders, and the common
factor determines where a reduced term may have a simple prime.
We now combine the local bounds at the largest permitted cost
for each of those possibilities.

\begin{thm}[Height intervals]\label{thm:step24height}
For $1\le d<24$,
$a\in\{1,4,9\}$ dividing $d$ and $\gcd(x,d)=a$, a
progression of positive powerful terms requires $u<2^H$,
where $u=x/a$ and $H$ is given below. The entries apply
even without minimality of $d$.
\[
\begin{array}{c|rrrrrrrrrrrr}
 d&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
 a=1&45&45&50&45&59&50&64&54&48&59&72&49\\
 a=4&&&&45&&&&45&&&&54\\
 a=9&&&&&&&&&45&&&
\end{array}
\]
\[
\begin{array}{c|rrrrrrrrrrr}
 d&13&14&15&16&17&18&19&20&21&22&23\\\hline
 a=1&75&65&77&54&80&48&82&58&83&72&85\\
 a=4&&&&45&&&&63&&&\\
 a=9&&&&&&45&&&&&
\end{array}
\]
\end{thm}
\begin{proof}
Suppose $u\ge2^H$. Set $Y=2^{2H}/v^2>2^{58}$, and for
the fibre with $A=u^2$, $B=u^2-v^2$ use the marks and targets
\[
 P_U=[\zeta-\zeta^{-1}U:U-1],\qquad P_\omega\quad(\omega^{12}=1).
\]
These marks lie outside $\mathbb P^1(F)$ since membership
would give $|U|=1$ and $64|y|\le2000$. Summing the
comparison \eqref{eq:relative8} gives the following estimate. The content of $f$
is $\gcd(64,v^2)$, since $(u,v)=1$. By Gauss's lemma the sum
of ordinary heights of the roots is the logarithmic Mahler
measure minus the log content. The metric sends each
representative to a vector of squared norm $1+|U|^2$. Its
excess over the ordinary logarithmic height at infinity is
$\tfrac12\log(1+\min(|T|,|T|^{-1})^{1/6})$.
Summing over the three groups of twelve inner roots and the
twelve outer roots yields
\[
 \sum_p(\log p)\,G_p+\log\gcd(64,v^2)
 \le \log A+6\log 2+48\Phi+E(Y).
\]
Here $G_p$ is the sum over marks of the normalized local
contribution $(V_{\mathfrak p}-w_{\mathfrak p}\log2)/R$,
averaged with weights $n_{\mathfrak p}$ over the places of $E$ above $p$. With $A>B$ and
$y\ge Y$ one may take
\[
 E(Y)=18\log(1+(11.4/Y)^{1/18})+6(32/Y)^{1/6}+32/Y.
\]
Indeed on $|T|=1$ the term $64AT^3$ dominates. Each of
the three inner roots has $|T|^3\le2000/(64Y)$, hence
$|T|<10^{-5}$, improving the numerator to $11.4$.
For the outer root,
$64Y\le |T|\,|1-1/T|\,|1-9/T|^3\le2000|T|$, so
$|T|^{-1}\le32/Y$. The unit-circle
bound contributes at most $32/Y$ beyond $\log(64A)$.

For the functions $I_1,I_2$ of Section~\ref{ap:input} write
\[
 s(w,q)=\frac{12}{R}
 \left(\int_1^L I_{o(z)}(wz;1,q)\frac{dz}{z^2}-w\log2\right),
 \quad \sigma=s(.1734,3/4),\quad \sigma'=s(1/6,5/6).
\]
The enclosures give $1.42104825<\sigma<1.42104826$
and $\sigma'>1.48017141$. At $p\ge5$ use the local calculation in Section~\ref{sec:local4}. Each positive $m=v_p(A)$ is
at least four. The twelve simple centres have contact $m$
and coefficient valuation at least $m-1$, so weight $.1734m$
gives $m\sigma$. The triple centres have no loss, nor do the
double centres at positive $n=v_p(B)\ge2$. At a pole $p\mid v$ with $p\ge5$
the indices $12,36$ and order $2$ cost at most $44\lambda$
in total. These are all possibilities at such primes.

\smallskip\noindent\emph{The two ramified primes.}
We give details of the new integrals so that the change of
profile can be checked separately. For a zero-weight dyadic
mark of exact depth $c$ and relative coefficient valuation
at least $-D$, let $L_2(c,D)$ denote $\lambda D$ minus
the integrated saving over the isolated readings.
The three words have normalized masses $52,56,126$ divided by
$551$, by splitting $[1,2)$ at $9/8,13/10$.
The following columns are lower bounds on savings in units
of $1/128$ before weighting.
\[
\begin{array}{cc|rrr}
 c&D&1122&1121&122\\\hline
 3/4&0&80&72&56\\
 1&0&80&80&64\\
 1/4&1&76&60&80\\
 1/8&1&62&46&80\\
 1/2&1&88&80&80\\
 3/8&1&88&72&80
\end{array}
\]
Use the sequences $322103,32210,22110$ respectively, with
slots numbered from zero. In each column apply
Lemma~\ref{g18:word} with three propagation rounds to each
of the eight intervals $[jD/8,(j+1)D/8]$, $0\le j<8$, and
take the minimum. Independently, Corollary~\ref{ap:affine}
returns the displayed values as the exact minima of the
prescribed rules. They are lower bounds for the actual local
savings since propagation may lose information.
At three the words $121,12,22$ have
masses $63,225,24$ divided by $551$, splitting at $L/9,\alpha$.
The three savings in Section~\ref{sec:read4} give
\[
 L_3(D)=\lambda D-
 \bigl(63\min(D/3,2/9)+225/6+24/3\bigr)/551
       \qquad (D\ge1/2).
\]
In each formula we use the certified lower savings to define
an upper bound on the loss.

Put $D_p=m\sigma-G_p-v_p(\gcd(64,v^2))$ at $p=2,3$,
where now $m=v_p(A)$, $n=v_p(B)$ and $\ell=2v_p(v)$.
At a simple ramified contact of depth $c\ge3$, weight
$c/6$ gives $c\sigma'$ on the twelve marks since the
coefficient has depth at least $c-1/2$. Keep the additional
amounts $J_2=3/(2R)$ and $J_3=1/R$ of
Section~\ref{sec:read4}. Indeed the lower
slots at $1\le z<p$ used there have order one for $z<2$,
and the upper slots at $pz$ run through $[2,4)$ or $[3,6)$.
The saving is taken before bounding the double-slot contribution below by the slope at $5/6$. On a single upper slot at two one still has
$c-cpz/6\ge1/2$ since $pz<\alpha$.

For odd $v$ and $4\nmid a$ the centre $u$ is even, since
otherwise one neighbour has order one at two. Thus $m\ge4$
is even. Using the dyadic contact estimates of Section~\ref{sec:local4}
for $m=4,6,\ge8$ gives
\[
 D_2\le\max\{4\sigma+48L_2(3/4,0),\
 6\sigma+48L_2(1,0),\
 8\sigma-3\sigma'+36L_2(1,0)-J_2\}< -2.84213 .
\]
The last expression decreases with $m$ after $8$, since
the simple depth is $m-5$. If $a=4$ and $v$ is odd, also
allow $2\sigma+48L_2(1/2,1)$ for $m=2$ and $48L_2(3/8,1)$
for $n\ge2$. This gives $D_2<.96914$. For even $v$,
Lemma~\ref{lem:squarepole} and the content give
\[
 D_2\le
 \begin{cases}
 48L_2(1/4,1)-2=-1480/551&\ell=2,\\
 48L_2(1/8,1)-4=-2015/551&\ell=4,\\
 96\lambda-6&\ell=6,8.
 \end{cases}
\]
The last line uses the isolated bound $D=2$ from
the pole calculation in Section~\ref{sec:local4}.

For $3\nmid v$ exactly one reduced term is a multiple of
three. Unless $a=9$, one has $m\ge4$ or $n\ge2$.
The ternary contacts of Section~\ref{sec:local4} give
\[
 D_3\le\max\{4\sigma-3\sigma'+36L_3(4/3)-J_3,\
                  48L_3(9/8)\}<7.65748 .
\]
Here the simple depth $m-1$ again makes the first expression
largest at $m=4$. If $a=9$, the possibilities $m=2$ and
$n=1$ add respectively
\[
 2\sigma-s(1/6,1/2)+36L_3(5/3),\qquad
 12L_3(17/12)+36L_3(61/36)
\]
to the list of upper bounds, giving $D_3<12.93648$.
At $3\mid v$ use
\[
 D_3\le12L_3(3/2-\ell/12)+36L_3(5/2-(2+\ell/3)/12),
\]
equal to $9688/551,9176/551$ for $\ell=2,4$ respectively.

\smallskip\noindent\emph{Conclusion.}
Let $v_*$ be the part of $v$ prime to six. It is squarefree
in this range. Summation of the local estimates gives, with
$c_f=\gcd(64,v^2)$,
\[
 \sigma\log A-D_2\log2-D_3\log3-44\lambda\log v_*
 \le \sum_p G_p\log p+\log c_f .
\]
Combining this with the upper height estimate, using
$\sigma>1$ and $\log A\ge2H\log2$, gives
\[
 2H(\sigma-1)\log2
 \le (6+D_2)\log2+D_3\log3+44\lambda\log v_*+48\Phi+E(Y).
\]
For every entry in the table \path{bounds.py} certifies the
strict opposite inequality by rational arithmetic. It integrates
each affine piece exactly up to logarithms, bounds the logarithms
by the odd series with a geometric remainder, and takes upper
roots on the grid of mesh $10^{-20}$. This proves the height
bounds.
\end{proof}

\section{Two squarefree coefficients and a continued fraction}
\label{sec:cf24}
The finite problem admits a different decomposition. Two
selected terms with bounded squarefree coefficients usually
determine a convergent of a quadratic irrational. In particular
the number of big integer tests for each pair of coefficients
grows at most logarithmically with the height. This avoids
separate Pell families for the individual odd steps.

Write $Y_i=u+(i-1)v$, $0\le i\le2$. Take $j=1$ if $4\mid v$
or $a=4$, and $j=2$ otherwise. The selected terms are $Y_0$
and $Y_j$, with difference $\Delta=jv$. They are coprime.
For adjacent terms this follows from $(u,v)=1$. For the two
endpoints it follows in addition from their oddness, since
when $v$ is odd and $a\ne4$ the centre is divisible by four.

Write
\[
 Y_0=A_0 t^2,\qquad Y_j=B_0 s^2,\qquad
 B_0s^2-A_0t^2=\Delta ,
\]
with $A_0,B_0$ squarefree. They are the products of primes
of odd order in the two terms. In particular
\[
 (s,t)=1,\qquad A_0/(A_0,a)\mid t,\qquad B_0/(B_0,a)\mid s .
\]
The two divisibilities follow because an odd order away from
$a$ is at least three. We use a cutoff $K$ on both coefficients.

\begin{lem}[The bounded pair]\label{lem:cf24}
Assume $v<u<2^H$. Put $D=A_0B_0$ and let $p_i/q_i$ be the convergents of
$\sqrt D/B_0$ when $D>1$. If $D>1$ and $D\ge\Delta^2$, every solution
above has $s/t=p_i/q_i$ for some $q_i\le
\sqrt{(2^H-v-1)/A_0}$. If $1<D<\Delta^2$, it suffices at
each such index to test
\[
 (s,t)=b(p_i,q_i)+c(p_{i-1},q_{i-1}),\qquad
 |c|\le1+\left\lfloor\frac{\Delta}{2\lfloor\sqrt D\rfloor}\right\rfloor,
 \quad q_i\le t<q_{i+1},
\]
with $p_{-1}=1$, $q_{-1}=0$. If $D=1$, the test reduces to
$(s-t)(s+t)=\Delta$.
\end{lem}
\begin{proof}
The product $D$ is squarefree since the two coefficients are
coprime. For $D>1$, set $\theta=\sqrt D/B_0$. Then
\[
 0<s/t-\theta=\frac{\Delta}{B_0 t^2(s/t+\theta)}
                       <\frac{\Delta}{2\sqrt D\,t^2}.
\]
For $D\ge\Delta^2$ the result follows from Legendre's
continued-fraction criterion. Otherwise choose $i$ with
$q_i\le t<q_{i+1}$. The two consecutive convergents give a
unimodular basis, so
\[
 |c|=|p_it-q_is|
       \le t|p_i-q_i\theta|+q_it|s/t-\theta|
       < 1+\frac{\Delta}{2\sqrt D}.
\]
For each signed $c$ the stated interval for $t$ gives a finite
integer interval for $b$. These choices cover every possibility.
\end{proof}

\paragraph{Enumeration.}
The program \path{pairs.cpp} takes every ordered pair
$1\le A_0,B_0\le K$ of squarefree, mutually coprime coefficients
prime to $v$. For each odd prime dividing $v$ their Legendre
symbols agree, since $Y_0\equiv Y_j\not\equiv0$ modulo that
prime. For $a\ne4$, both selected terms are odd, so
$B_0\equiv A_0+\Delta\bmod8$. If also $v$ is odd,
$A_0+v\equiv0\bmod4$. We discard pairs violating these tests.
The partial quotients use $P=0,Q=B_0$ initially. With
$m=\lfloor\sqrt D\rfloor$ take $k=\lfloor(m+P)/Q\rfloor$,
then $P'=kQ-P$, $Q'=(D-(P')^2)/Q$. This is the ordinary
complete-quotient recurrence. Each $k\le 2m$. In the recorded
runs $m\le 2^{17}$ and the current denominators are below
$2^{43}$. Since $p_i<q_i\theta+1\le\sqrt{2^H/B_0}+1$,
the next numerators and denominators fit in unsigned 64-bit
integers. For the exceptional small products $m<\Delta\le46$
one has $|c|\le24$ and $q_{i+1}\le(2m+1)q_i$.
The code extends both endpoints of the integer range for $b$
by one after division towards zero. Hence $|b|<120$ even in
the enlarged loop, and the signed combinations fit in 64 bits.
For any solution $s,t\le\sqrt{2^{85}+23}<2^{43}$, so the
preliminary cutoff $s,t<2^{45}$ is harmless. At the identity
test both products are below $2^{107}$ and can be checked in
unsigned 128-bit arithmetic. The code then tests the three
terms outside the primes of $a$.
After trial division through $2^{18}$, at most four prime
factors counted with multiplicity remain. Such a residual is
powerful exactly when it is a square or a cube.

The count of ordered coefficient pairs after the preliminary
restrictions is $719\,524\,490$. The continued fractions use
$14\,112\,016\,084$ convergents. There are $176$ visits to the
final test of the three terms, with no hit. For the positive
control $d=24$, $a=1$, $H=16$, $K=1024$, the same code returns
$A_0=B_0=1$, $t=1$, $s=5$ and the progression $1,25,49$.

\paragraph{The complementary ranges.}
If at least one selected coefficient exceeds $K$, take its
position $i\in\{0,j\}$. The corresponding term has the form
\[
 Y_i=f b^3 y^2,\qquad
 f\mid\operatorname{rad}(a),\qquad b\ \text{squarefree},\quad
 (b,d)=1,\quad (y,v)=1,\quad fb>K .
\]
Here $f$ is the product of the exceptional primes occurring
to odd order. The bound is $fb^3y^2\le 2^H+v-1$.
Each generated term determines $u$ and the other two terms.
We keep $v<u<2^H$. When $a\ne4$, the centre is odd for
even $v$ and divisible by four for odd $v$. For $3\nmid v$
and $a\ne9$, exactly one reduced term must be a multiple of
nine. These are necessary restrictions. The enumeration may
retain some extra terms, for instance when $f$ and $v$ have
a common prime.

When $Y_i$ is generated, the two entries still to be tested
are determined by its position. In increasing index order
their index sets are $\{1,2\}$, $\{0,2\}$ and $\{0,1\}$ for
$i=0,1,2$ respectively. The routine \path{tail_checked.cpp}
uses these three cases for $d\le12$, all even steps, and the
additional common-range tests below. It removes powers of two,
first rejecting exact
order one unless $a=4$. It removes all powers of three when
$a=9$. At all remaining odd primes up to $32768$ it rejects
order one and strips higher powers. Here $H\le72$, so
$32768^5>2^H+v-1$ and the final square or cube test suffices.
The character filter of Section~\ref{sec:addsteps} is applied
after the first 80 odd primes with multiplier limit $45000$.
All root tests use integer corrections. The program checks
the decision against trial division on $20\,000$ small inputs
for each type of exceptional prime and also tests $10\,000$
constructed powerful integers.

The table gives the pair counts $P$, the visits $F$ to the
three-term test in the bounded part, and the visits $T$ from
the two complementary positions before the final tests of the
other terms. For the first row the cutoff is $1024$, except
for $d=5,10$ with $4096$, $d=7$ with $8192$, and $d=11$
with $32768$. The upper exponents are those of
Theorem~\ref{thm:step24height}.
\[
\begin{array}{c|r|r|r|r|r}
d&a&K&P&F&T\\\hline
1\text{--}12,\ 16&\text{all}&\text{varies}&9\,842\,529&102&108\,707\,303\\
14&1&32768&14\,953\,938&4&12\,564\,681\\
18&1&4096&180\,060&5&87\,570\\
18&9&4096&601\,396&7&82\,062\\
20&1&8192&859\,790&3&1\,837\,010\\
20&4&8192&6\,872\,569&25&45\,215\,984\\
22&1&65536&65\,150\,626&15&114\,884\,243\\\hline
13&1&131072&133\,428\,682&2&118\,714\,719\\
15&1&131072&32\,993\,599&0&140\,876\,965\\
17&1&131072&137\,752\,963&3&709\,401\,237\\
19&1&131072&139\,309\,051&6&1\,444\,636\,737\\
21&1&131072&35\,925\,455&1&1\,286\,107\,636\\
23&1&131072&141\,653\,832&3&4\,190\,168\,412
\end{array}
\]
For the last six rows both endpoints are odd. For odd $b,y$
the sign in $u=b^3y^2\pm d$ is fixed by $u\equiv0\bmod4$.
The counts $T$ there impose the entire coprimality condition
$(by,d)=1$. The independent program \path{odd_count.py} fixes
$y$ first and counts $b$ by residues modulo $36$ with exact
cube-root endpoints for the two signs. For the earlier rows
\path{audit.py} checks both position counts by the same change
of order. It also checks every $P$ by M\"obius inversion on
the common divisor of the two coefficients. A count establishes
the size of a domain and must be paired with the actual test of
the terms in that domain.

\paragraph{A common finite range.}
We repeated the twenty rows with $H<64$ at $H=64$ and
$K=16384$ throughout. These additional checks used
\path{pairs.cpp} and \path{tail_checked.cpp}.
The independent counts of \path{audit.py} give
$282\,474\,877$ coefficient pairs and $439\,848\,295$
visits in the complementary positions. The bounded part has
$171$ visits to the final test. Neither part returns a hit.
These numbers overlap earlier checks and are kept separate.

For the last six odd steps, the earlier bounded pairs already
cover $u<2^{64}$. A separate run of \path{tail_checked.cpp} at
$H=64$, $K=131072$ visited $12\,429\,986$ positions with
no hit. These checks give a finite result even independently of
the larger odd endpoint searches.

\paragraph{An independent control.}
We also generated all $72\,767\,527$ powerful integers up to
$2^{50}+23$ as $b^3y^2$ with $b$ squarefree. The parity of each
prime exponent determines $b$ uniquely. Each odd exponent
in a powerful integer is at least three, so $b^3$ divides
the integer and the remaining quotient is a square.
After sorting, there were $506$ pairs $X<x<2^{50}$ with
$0<x-X\le24$. Looking up $2x-X$ gave just $1,25,49$.
The extra $23$ units at the upper boundary ensure that every
possible last term is present. This control uses neither
continued fractions nor the character filter.

\begin{thm}[A common finite range]\label{thm:step24finite}
The finite tests exclude every progression of positive powerful
terms with $0<d<24$ and $x<2^{64}$. No height comparison is
needed for this assertion.
\end{thm}
\begin{proof}
Choose a counterexample of least step.
If a cube of a prime divides $\gcd(x,d)$, dividing all terms by
that prime reduces both the step and the centre. The earlier
argument therefore gives $a\in\{1,4,9\}$ and $u=x/a<2^{64}$.
Every such row has been tested to at least this height.
The cases of two bounded coefficients and of at least one
larger coefficient exhaust the possibilities.
\end{proof}

\paragraph{Completing the larger odd ranges.} For the six large odd endpoint ranges, \path{ends.cpp}
generates $b>131072$ and the allowable residue classes of $y$
modulo $18$ if $3\nmid d$ and modulo $6$ otherwise. In the first
case the sign $\varepsilon\in\{-1,1\}$ is fixed by
$b+\varepsilon d\equiv0\bmod4$. Then $b\bmod36$ and
$y\bmod18$ determine whether $b^3y^2+\varepsilon d$ is
$0,d$ or $-d$ modulo nine. In the second case $d=15$ or $21$,
so it suffices to require $3\nmid y$ and $(d/3)\nmid y$.
For the other four steps $d$ is prime, and $d\nmid y$
completes the test. Put $X=b^3y^2$. The remaining terms
are $X+\varepsilon d$ and $X+2\varepsilon d$. The first is
divisible by four and the second is odd, so neither can have
dyadic order one. It tests
for prime orders of one in two batches through the first
80 odd primes not dividing $d$. The exact test strips powers
of two and uses the quadratic and cubic classes as before,
now with multiplier bound $150000$.
Indeed $150000^5>2^{85}+23$. Testing the remaining primes
through $\lfloor(2^H+d-1)^{1/5}\rfloor$ leaves a cofactor
which must be a square or a cube. The six large ranges
account for $7\,889\,905\,706$ visits. The separately
generated counts agree in every row and there is no hit.

\begin{thm}[The least common difference]\label{thm:step24}
Using Proposition~\ref{hyp:step24} and the finite tests, the least
positive common difference of a three-term progression of positive powerful integers is $24$.
\end{thm}
\begin{proof}
If a step below $24$ occurs, choose the least such step.
Division by a prime whose cube divides $\gcd(x,d)$ would
contradict minimality. Thus the common factor belongs to
$\{1,4,9\}$. Theorem~\ref{thm:step24height} puts the reduced
centre strictly below $2^H$ for that very pair $(d,a)$.
The bounded pairs and the complementary ranges exhaust this
interval, including the portions above $2^{64}$ when $H>64$.
Every row has zero hits, a contradiction.
The progression $1,25,49$ attains equality. This proof uses
the progression profile directly and does not require the
separate estimate for step five in Proposition~\ref{g18:input}.
\end{proof}

\subsection{Uniqueness at equality}\label{sec:equality24}
At step $24$ the search must distinguish a genuine solution from a surviving residue class. We first reduce to two possible common divisors and then check the entire equality range, retaining the actual progression.

\begin{thm}\label{thm:equality24}
Among progressions of positive powerful integers of step $24$ and centre below $2^{64}$,
the only one is $1,25,49$. The same assertion holds at
every height by the comparison in Proposition~\ref{hyp:step24}
and the finite tests below.
\end{thm}
\begin{proof}
Here $a=\gcd(x,24)$ can be $1,4$ or $8$. No factor three
can divide $a$, since otherwise $9\mid24$. If $8\mid x$,
division of the three terms by two gives a powerful progression
of step $12$. Use Theorem~\ref{thm:step24finite} in the
finite range and Theorem~\ref{thm:step24} at arbitrary height.

For the two remaining cases the argument of
Theorem~\ref{thm:step24height} applies verbatim at the local
orders already treated. In both cases $v_*=1$ and the order
of $v^2$ at three is two. For $a=1$ the dyadic order is six,
and for $a=4$ it is two. The upper estimates in
\path{extend.py} for the right hand side divided by
$2(\sigma-1)\log2$, evaluated at the indicated cuts, are
$71.19199$ at $H=72$ and $49.35159$ at $H=50$, respectively.
The tests below enlarge the latter interval. Their validity
inside the stated ranges requires no height estimate.
\[
\begin{array}{r|r|r|r|r|r}
a&H&K&P&F&T\\\hline
1&72&65536&46\,180\,029&3&103\,998\,002\\
4&64&8192&2\,890\,135&3&37\,113\,810
\end{array}
\]
The counts use the same convention as above. In the second row
the two values $f=1,2$ contribute $18\,471\,630$ and
$18\,642\,180$ visits. Neither complementary search gives a
hit. The only successful bounded pair has $a=1$, $A_0=B_0=1$,
$t=1$, $s=5$, with adjacent terms $1$ and $25$.
The remaining term is $49=7^2$. This proves the uniqueness
statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{front24}]
For $d<24$ use the finite assertion of
Theorem~\ref{thm:step24finite} below $2^{64}$ and
Theorem~\ref{thm:step24} in the global case. At $d=24$
apply the corresponding assertion of
Theorem~\ref{thm:equality24}. The three squares $1,25,49$
attain the stated minimum.
\end{proof}

\section{Comparison with related work}\label{sec:comparison}
Pham \cite[Theorem~1.3(b)]{pham26} proves, using the spectral-height theorem and local estimates from the Erd\H{o}s--Mollin--Walsh preprint, that $d>x^\beta g^{.7-\beta}/C_g$, where $\beta=0.07124296\ldots$, $g=\gcd(x,d)$, and $C_g=5.56$ for odd $g$ and $6.62$ for even $g$. His uniform estimate is $d>x^\beta/5.56$. The general bound here gives $d>x^{1/12.409}/2^{34/12.409}$, with exponent $0.08058667\ldots$, under Proposition~\ref{g18:input}. The refinement of gaps by prime support is useful at fixed steps. For $g=1$, the comparison of the resulting upper bounds on $\log_2 x$, rounded here only for display, is
\[
\begin{array}{r|rrr}
d & \text{Pham} & \text{present bound} & \text{search bits}\\ \hline
6&71.03&66.08&67\\
7&74.15&68.84&69\\
10&81.37&75.22&76\\
11&83.30&76.93&77\\
12&85.06&66.08&67
\end{array}
\]
At step 12 the radical bound uses 6 and the search also treats $g=4$. Pham's Theorem~1.1 treats steps 1 and 2 and the product of three consecutive integers. Its weighted heights are different from the centre used in this table. The separate asymptotic estimate of justin on the span of three powerful numbers \cite{span} has exponent greater than $1/5$ under a joint radical inequality. It also applies to the span $2d$ of a progression for sufficiently large $x$. The explicit bounds here apply at fixed differences and supply the limits for the finite tests.

\subsection{A restriction on common factors}
The radical in Theorem~\ref{front0} matters already at twelve. Replacing it by the step would increase the binary exponent for $a=1$ by $12.409$ bits. At $a=4$ the bound for the reduced centre still uses $\operatorname{rad}(12)=6$. Merely assuming that the three reduced terms are powerful at two would discard valid candidates before examining their odd parts. Indeed, $4\cdot2=8$ is powerful even though $2$ has a simple prime divisor.
\subsection{Larger orders at the centre}

For $r\ge3$ the radical bound of Theorem~\ref{h18:ap} is only one available estimate. Apply Hotta's Proposition~9.1 \cite{Hotta9} with endpoints $x^2$ and $x^2-d^2=(x-d)(x+d)$. The first is $2r$-full, the second powerful and at least three. The gap is $d^2$. A row with exponents $i,j$ gives $\log_2 x<i/2+j\log_2 d$. For comparison take
$\gcd(x,d)=1$ and use Theorem~\ref{h18:ap}. The upper lines
below are written as $a+b\log_2 d$. For a powerful step,
$\operatorname{rad}(d)^2\mid d$, so $b$ can be halved since
$\gamma_r/2>1$.
\[
\begin{array}{c|ccc}
 r & \text{Hotta} & \text{general step} & \text{powerful step}\\\hline
3&(49.5,15.74)&(31,10.969)&(31,5.4845)\\
4&(34,10.57)&(30,10.551)&(30,5.2755)\\
6&(32,9.61)&(29.5,10.274)&(29.5,5.137)
\end{array}
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\foreach \pos/\r/\i/\j/\a/\b in {0/3/49.5/15.74/31/10.969,1/4/34/10.57/30/10.551,2/6/32/9.61/29.5/10.274}{
\begin{scope}[xshift={4.65cm*\pos},x=.66cm,y=.036cm]
\node at (3,157) {$r=\r$};
\foreach \yy in {40,70,100,130}{
\draw[black!14] (0,\yy)--(6,\yy);
\ifnum\pos=0\node[left] at (0,\yy) {\yy};\fi}
\draw[black!65] (0,148)--(0,25)--(6,25);
\foreach \xx/\d in {0/1,2/4,4/16,6/64}{\node[below] at (\xx,25) {\d};}
\draw[black!60,thick,dashed] (0,\i)--(6,{\i+6*\j});
\draw[citeblue,thick] (0,\a)--(6,{\a+6*\b});
\draw[urlgreen,very thick] (0,\a)--(6,{\a+3*\b});
\end{scope}}
\end{tikzpicture}
\caption{Bounds on $\log_2 x$ against $d$ on a binary log scale.
Grey dashes show Hotta's rows R5, R7 and R11. Blue shows the
general bound of Theorem~\ref{h18:ap} and green its specialization
to powerful differences. The blue and green lines use $\gcd(x,d)=1$.}
\label{fig:stepcurves}
\end{figure}
For example, at $r=6$ the blue line has the smaller intercept
but the larger slope. Its crossing with the grey line occurs
at $\log_2 d=2.5/(10.274-9.61)$. The green line remains below
both for every $d>1$ in its domain.

\subsection{A height bound from the counted Witt estimate}\label{ap:counted}
For a fixed step a rational radical estimate gives a separate
route to finiteness. To specify the required input, call $W>1$
admissible if, for coprime positive integers $a,b$ with $a+b=c$,
\[
 \operatorname{rad}(abc)^{42}\le c^{41}\quad\Longrightarrow\quad c<W.
\]
Set $T_0(t)=t$ and $T_{i+1}(t)=2^{T_i(t)}$. The counted
estimate in \cite{wcount} supplies $W=T_3(525.339)$ using the
counted vanishing input of Alp\"oge, Anonymous and Claude.
A distinct version, \cite[Theorems~C and 9.2]{wsparse},
supplies $W=T_3(525.495)$ under the binary elimination and
general arithmetic vanishing hypotheses specified there.
We separate both inputs from the elementary implication below.

\begin{prop}\label{ap:witt}
Let $W$ be admissible. If $x-d,x,x+d$ are positive powerful integers with $d>0$ and $g=\gcd(x,d)$, then
\[
 x<g\max\{\sqrt W,\operatorname{rad}(d)^{42/19}\}.
\]
\end{prop}
\begin{proof}
Write $u=x/g$ and $v=d/g$. In the primitive sum
$(u-v)(u+v)+v^2=u^2$ the radical $R$ of the three entries is
$\operatorname{rad}(uv(u-v)(u+v))$. Every prime not dividing
$d$ that occurs in this product has order at least two in
$u(u-v)(u+v)$, since it does not divide $g$ or $v$.
Charging the other primes just once gives
\[
 R\le\operatorname{rad}(d)\sqrt{u(u^2-v^2)}
 <\operatorname{rad}(d)u^{3/2}.
\]
If $u^2\ge W$, the contrapositive gives $R>u^{41/21}$.
The difference of exponents is $19/42$, proving the estimate.
\end{proof}
For either displayed choice of $W$ the first term alone exceeds
the range of the finite tests. The minimum and uniqueness use
the short profile instead.

\section{Scope and limitations}
The finite exclusions rely on the enumeration, congruence filters
and integer root tests. They hold within the stated intervals
independently of the spectral comparison. Both proofs for
unrestricted heights invoke \cite[Theorem~10.2 and Lemma~10.3]{ASH9}.
Proposition~\ref{hyp:step24} verifies the specialization to the
two profiles, including the case of an unstable flag. The
longer profile yields Proposition~\ref{g18:input} and excludes
steps through twelve with the first set of searches. The
shorter profile supplies the intervals for the minimum and
uniqueness. Neither theorem of OpenAI by itself asserts that
$24$ is the least difference. The specialization, the local
inequalities and the coverage of the finite intervals are
needed to obtain that conclusion. The counted Witt result
enters only Proposition~\ref{ap:witt}.

\section{Code and reproducibility}
The computational material used here is available in the public
repository \cite{campanacode}. Paths are relative to the root of
that repository at the cited revision of the main branch, unless
a different directory or historical revision is specified. Use
the archived versions of the programs, not the most recent
substitute for a specific search. Run all programs with assertions
enabled. The principal guide
\path{paper/series/v12/Reproduction/progressions/README.md}
identifies the complete coverage certificate for the minimum
step and equality. The program \path{replay.py} in that directory
uses Python 3.11 or later, GNU C++17, OpenMP and unsigned
128-bit integer arithmetic. Its default mode checks the
analytic constants, coverage and controls; the full mode
also repeats the bounded searches and complementary ranges.

\paragraph{External input and analytic constants}
For the separate fixed-step argument,
\path{paper/series/v12/Reproduction/witt/check.py}
checks the radical implication in the combined declaration
of \cite{wcount}. This checks the reported statement, without
repeating the external proof verification. Supply the path to
the separate checkout at the revision in \cite{wcount};
the expected output is
\path{paper/series/v12/Reproduction/witt/check.log}.

We ran \path{paper/series/v8/Reproduction/progress/transfer.py}
to check the two scalar costs, the margins in the unstable
case and the local and global tables in
Appendix~\ref{sec:bothgap}. It uses rational enclosures and
tests 360 dyadic reading intervals and seven ternary losses.
The output is recorded in \path{transfer.log} in that directory.

\paragraph{Integer domains for the minimum step}
For Theorem~\ref{front24} we used
\path{paper/series/v6/Reproduction/}. In \path{progress/},
\path{bounds.py} and \path{extend.py} check the height enclosures
for all $32$ pairs $(d,a)$, including the two rows at equality.
We used \path{pairs.cpp} and \path{eq.cpp} on the bounded
coefficients and \path{oddsteps/ends.cpp} on the six larger
odd ranges. The programs \path{audit.py}, \path{odd_count.py}
and \path{equality.py} check the sizes of the domains.
All three are in \path{paper/series/v6/Reproduction/progress/}.
The replay compares \path{initial.log}, \path{even.log},
\path{odd.log}, and \path{eq.log} with the bounded searches;
the complementary runs are recorded in \path{initial_tail.log},
\path{tail.log}, \path{ends.log} and \path{eq_tail.log}.
The independent count files are \path{audit.log},
\path{odd_count.log}, \path{uniform_audit.log} and
\path{equality.log}, located in the replay directory.

The directory \path{paper/series/v12/Reproduction/progressions/}
contains the replay logs and three additional checks.
The program \path{affine.py} verifies all $63$ dyadic entries
for the two profiles by Corollary~\ref{ap:affine}, using
$626$ closed intervals including singleton cases.
The control \path{direct.cpp} lists the powerful integers
through $2^{50}+23$. Finally \path{tail_checked.cpp} checks
the complementary ranges through $72$ bits. When the upper
endpoint was generated, the earlier \path{tail.cpp} repeated
the test of the lower endpoint in place of the centre.
This could admit an extra candidate but could not discard
a valid progression. The corrected program tests the centre
in that branch. A small control takes $(d,a,H,K)=(22,1,16,4)$.
The endpoint $125=5^3$ gives a lower term $81=9^2$ and centre
$103$. The first test passes, but the prime centre fails. This
is the only candidate to reach the second test in that control.

Run \texttt{python3 replay.py} there for the profile checks, the
direct control and the coverage audit. Add \path{--full} to rerun
the coefficient and endpoint searches and compare all integer
columns. The running times are excluded from the comparison.

\paragraph{Earlier independent certificates}
The \href{https://github.com/sapinedamo/weak-campana-sums/tree/a2703f9e534b4ec6e1d1228a04b62e448d6cfd17/paper/series/Reproduction/Progressions}{sources and logs}
are in \path{paper/series/Reproduction/Progressions/} at revision
\texttt{a2703f9}. All paths below are relative to that directory.
\begin{itemize}[leftmargin=*]
\item \path{earlier/small.cpp} independently checks the 28 earlier
ranges in Theorem~\ref{h18:steps}. The rational calculations in
\path{earlier/gains.py} enclose the integrals, the exponents in
Figure~\ref{fig:exponents} and the dyadic margin at $d=5$.
Their outputs are \path{earlier/small.log} and \path{earlier/gains.log}.
\item \path{better.cpp} tests $d=6,7,10$. The program \path{pell.py}
checks the 27 exceptional Pell pairs at $7$ and the three height
cutoffs. The parameters and log names appear in \path{RUN.md}.
\item \path{extra/eleven.cpp} tests $d=11$ and \path{extra/twelve.cpp}
tests both reduced differences $12$ and $3$ at $d=12$.
The script \path{extra/bounds.py} verifies the cutoffs, size bounds
and exceptional square pairs. See \path{extra/RUN_extra.md} for the
arguments and corresponding logs.
\end{itemize}
Run \texttt{bash ../rerun.sh} from this directory to compile the
three additional C++ programs and compare their six runs and the
two Python checks against the logs, ignoring elapsed times.
The two checks in \path{earlier/} run separately as specified in
\path{../README.md}. The search tables in Sections~\ref{sec:addsteps}
and~\ref{sec:steps1112} count visits, so a centre can occur more
than once. None of the programs establishes the spectral inequality.

\appendix
\section{Derivation of the gap bounds}\label{sec:bothgap}
The argument for variable steps needs a longer interval of
readings. We retain the local charts of Section~\ref{sec:local4}.
All constants in this appendix refer to
$(L,\alpha,\beta)=(11,12/5,48/5)$, so
$R=215/176$, $\lambda=11/43$ and $\Phi<.145624$.

\subsection{Signed gaps and ordinary primes}
Let $C_0=A-B$, $K'=|C_0|$, $M=\max(A,B)$ as in
Section~\ref{ap:input}. Suppose $M\ge 2^h K'$ with $h\ge58$
and put $Y=2^h-1$. Then $|y|=|A/C_0|\ge Y$, and
$\log A\ge\log M-1/Y$. The height calculation at the start of
the proof of Theorem~\ref{thm:step24height} applies to either
sign. On the unit circle the bound for the polynomial is
$64A+2000K'\le64M(1+32/2^h)$. Since $2000/(64Y)<10^{-15}$,
the three inner roots satisfy $|T|<10^{-5}$. In particular the
same separation from $\mathbb P^1(F)$ and the same estimates
for the inner and outer roots hold. Proposition~\ref{hyp:step24}
now gives, with $G_p$ normalized as in that proof,
\begin{align}
 \sum_p G_p\log p+\log\gcd(64,K')&\le
 \log M+6\log2+48\Phi+E_h,\label{eq:gapglobal}\\
 E_h&=18\log(1+(11.4/Y)^{1/18})+6(32/Y)^{1/6}+32/2^h.\notag
\end{align}

Set $s=s_{2/3}$, $\sigma=s_{1-1/k}$, $\delta=\sigma-s$,
$e=s_{3/4}-s$ and $\Delta=s_1-s<.192836$.
The gains $s_d$ are nondecreasing and concave in $d$ because
$I_2$ is the minimum of affine functions. In particular
\[
 0<t\le t_0\le1/3\quad\Longrightarrow\quad
 \frac{s_1-s_{1-t}}t\le\frac{s_1-s_{1-t_0}}{t_0}.
\]
We show first that $\sigma m-G_p\le\Lambda_p$ at $p\ge5$.
There are twelve centres of index three over zero and
twenty-four of index two over one. The respective losses at
$m>0$ and $n>0$ are bounded by $12\lambda(3-m)_+$ and
$24\lambda(2-n)_+$. At a pole the two indices $12,36$
give total cost at most $\lambda W_p$. In fact, when
$p\mid\ell$ the logarithmic coefficient of $1/y$ is integral
by writing it as $p^\ell$ times a rational local unit. The
unit multiplier in Section~\ref{sec:local4} then gives
integral first coefficients at both centres.

At $m>0$ use weight $m/6$ on the twelve simple marks of
contact $m$. Their coefficient depth is at least $m-1$.
For $m\ge k$ this yields $m\sigma$ in total. For $3\le m<k$
the loss relative to that target is at most
$m(s_1-s_{1-1/m})\le3\Delta<.579$. When $m=1,2$, changing
the coefficient depth from $2m/3$ to $m-1$ costs at most
$12\lambda(1-m/3)$, since only the double interval is affected.
Adding the triple-centre cost gives $16\lambda(3-m)$ relative
to $ms$. The remaining $m\delta\le2\Delta$ fits the same
allowance. All weights used here have finite support.

\subsection{Joint readings at the ramified primes}
Changing the intervals changes the relative frequencies of the
words. At $2$ the split at $6/5,11/8$ gives the three words
$1122,1221,122$ of normalized masses $88/645,56/645,8/43$.
Apply Lemma~\ref{g18:word} with three propagation rounds and
eight equal bins in $[0,D]$. Read in orders $322103,322110,22110$
when $c>0$, and $223301,112203,11220$ when $c=0$. The following
three columns give lower bounds on the savings in units of
$1/128$ before weighting. Subtract their weighted sum from
$\lambda D$ to obtain the loss $L_2$.
\[
\begin{array}{cc|rrr|r}
 c&D&1122&1221&122&L_2(c,D)\\\hline
3/8&3/2&88&102&80&539/5160\\
3/8&1&88&102&80&-121/5160\\
7/16&3/2&88&103&80&357/3440\\
1/2&1&88&104&80&-16/645\\
5/8&1/2&90&96&78&-63/430\\
3/4&0&80&76&56&-563/2580\\
7/8&0&80&78&60&-1163/5160\\
1&0&80&80&64&-10/43\\
5/16&2&81&101&80&1241/5160\\
1/4&2&76&100&80&53/215\\
3/16&2&69&97&80&1321/5160\\
1/8&2&62&94&80&137/516\\
1/16&2&54&87&80&959/3440\\
0&3/2&63&96&80&93/688\\
0&7/6&49&96&80&223/3440
\end{array}
\]

At $3$ cut $[1,3)$ at $16/15,11/9,12/5$. The words
$122,121,12,22$ have masses $11/215,21/215,212/645,44/645$.
The last three savings are given in Section~\ref{sec:read4}.
For $122$ read $11220$. Put $q=(-\nu(\partial_F t))_+$ and
$f(q)=\min(q,1/2+(q-1/2)/3,2/3)$. The depths at the two
double slots after vanishing are at least $q$. Applying
Lemma~\ref{g18:prop} at slot zero first through slot one and
then through slot two gives at least $f(q)/3$. Include the
two gains at slot two and the correction for replacing $q$
by $D$ in the isolated bounds. The saving is at least
\[
 f(q)/3+\big(\min(1/2,3q)+\min(1/2,q)\big)/9+4(D-q)/9.
\]
This is concave in $q\in[0,D]$. For $D\ge1/2$ the endpoint
minimum is $\min(4D/9,1/9+f(D)/3)$. As at two, subtracting
the savings times their masses from $\lambda D$ gives
\[
\begin{array}{c|rrrrrrr}
 D&1/2&4/3&9/8&2&5/3&17/12&61/36\\\hline
 L_3(D)&44/1935&29/129&59/344&17/43&40/129&127/516&491/1548 .
\end{array}
\]
At either prime, an excess $\epsilon\ge0$ over $D$ costs at
most $\lambda\epsilon$ more. In fact if the actual negative
depth exceeds $D$, the input depths at $D$ are still valid
and each second pivot loses at most $\epsilon$ more. For
positive shifts the bonuses $J_2,J_3$ in Section~\ref{sec:read4}
hold unchanged with the new $R$, as the single upper slots
at two now satisfy $z<12/5$ and $[3,6)$ remains double.

\subsection{Local deficits and summation}
To account for the content in \eqref{eq:gapglobal}, put
\[
 D_p^0=ms-G_p-\mathbf1_{\{p=2\}}\min(6,\ell)-\lambda W_p .
\]
At two, for $1\le m\le6$, Section~\ref{sec:local4} gives
the following upper bounds by substitution in
$ms+48L_2(c,D)-16\lambda(3-m)_+$.
\[
\begin{array}{c|rrrrrr}
 m&1&2&3&4&5&6\\\hline
 c&7/16&1/2&5/8&3/4&7/8&1\\
 D&3/2&1&1/2&0&0&0\\
 D_2^0\text{ upper bound}&-1.8382&-2.5509&-2.9334&-5.0089&-3.9867&-2.9645
\end{array}
\]
At the simple contacts of depths $c=m-5$ for $p=2,m\ge7$
and $c=m-1$ for $p=3,m\ge2$, take weight $c/6$.
The twelve marks together contribute at least
$c s_{1-1/(2c)}+J_p$. For $c\ge2$ this is at least
$c s_{3/4}+J_p$, and since $s<s_{3/4}$ the deficit is
largest at the first such $m$. All other entries follow
from zero weights. At poles of order $\ell\ge6$ at two and
at every pole at three, the excess just described is covered by
$\lambda W_p$ using the last pole estimates at each prime in
Section~\ref{sec:local4}. Thus the remaining bounds are
\[
\begin{array}{c|l|l|r}
 p&\text{case}&\text{bound for } D_p^0&\text{upper value}\\\hline
 2&n=1&48L_2(3/8,3/2)-24\lambda&-1.1255\\
 &n\ge2&48L_2(3/8,1)&-1.1255\\
 &m\ge7&7s-2s_{3/4}+36L_2(1,0)-J_2&-2.9425\\
 &1\le\ell\le5&48L_2((6-\ell)/16,2)-\ell-\lambda W_2&-1.2232\\
 &\ell\ge6&12L_2(0,3/2)+36L_2(0,7/6)-6&-2.0441\\\hline
 3&m=n=0&12L_3(1/2)+36L_3(4/3)&8.3659\\
 &n=1&12L_3(17/12)+36L_3(61/36)-24\lambda&8.2326\\
 &n\ge2&48L_3(9/8)&8.2326\\
 &m=1&s+12L_3(1/2)+36L_3(2)-32\lambda&7.6858\\
 &m=2&2s-s_{1/2}+36L_3(5/3)-J_3-16\lambda&7.8957\\
 &m\ge3&3s-2s_{3/4}+36L_3(4/3)-J_3&8.4665
\end{array}
\]
The script \path{transfer.py} verifies the table entries by
rational arithmetic with outward rounding.

\begin{proof}[Proof of Proposition~\ref{g18:input}]
We now raise $s$ to $\sigma$. The preceding bounds give
$D_2^0+m\delta\le-1.1255$ for $m\le6$ since $\delta\le\Delta$.
For $m\ge7$ retain the actual gain of the twelve simple marks.
Relative to the bound at $m=7$ the increase is at most
\[
 5\delta+2e+c(\sigma-s_{1-1/(2c)})\le
 5\Delta+2e+2(s_1-s_{3/4})=7\Delta,
 \qquad c=m-5 .
\]
The inequality is the secant estimate with $t_0=1/4$.
Thus $-2.9425+7\Delta<-1.1255$ suffices.

At three the bound $8.4665$ covers the increase if $m\le2$.
For $m\ge3$ put $c=m-1$. The increase over the bound at
$m=3$ is at most
\[
 \delta+2e+c(\sigma-s_{1-1/(2c)}).
\]
If $m<k$ the secant estimate bounds this by $3\Delta<.579$.
Otherwise the parenthesis is nonpositive and nonincreasing,
so we can use
\[
 b_k=\left[\delta+2e-(k-1)(s_{1-1/(2(k-1))}-\sigma)\right]_+.
\]
Substitute these estimates in \eqref{eq:gapglobal}, using
$\sum m\log p=\log A\ge\log M-1/Y$ and the bounds at $p\ge5$.
This gives
\begin{align*}
 (\sigma-1)\log M&\le C_h+\delta/Y+b_k\log3+L_k,\\
 C_h&=4.8745\log2+8.4665\log3+48\cdot.145624+E_h+s/Y.
\end{align*}
At $h=h(k)$, for $k=4,\ldots,12,15$, the rational evaluation
of $C_h+\delta/Y+b_k\log3-h(\sigma-1)\log2$ is less than
$-.016$, with closest value below $-.0167$ at $k=7$.
Replacing $b_k$ by $\delta+2e$ gives an affine expression in
$\delta$ with slope $1/Y+\log3-h\log2<0$. Its upper bounds
at $(k,h)=(12,59),(15,58)$ are $-.3214,-.0267$,
respectively. Monotonicity of $\delta$ covers the two
intermediate integers and the entire tail. Exponentiation
gives \eqref{h18:strong}. In the complementary case
$M<2^h K'$ the first term in the maximum suffices.

Finally, at $d=5$ under the conditions of the proposition
use $k=4$, $h=115$, $A=x^2$ and $B=(x-5)(x+5)$.
The numerator is fourth-full, $B$ is powerful and the unique
pole is $5$ of order two, giving $L_4=44\lambda\log5$.
Since $m=v_2(A)\ge4$, use $-2.9645+6e$ for $4\le m\le6$.
For $m\ge7$, $c=m-5\ge2$ yields
$s_{1-1/(2c)}\ge\sigma=s_{3/4}$, so the increase is at most
$7e$. Replacing $-1.1255$ by these two bounds adds
$(t_m+1.1255)\log2$ to the right side, as asserted.
\end{proof}

\section*{Provenance}
The spectral theorem and change of coefficients are due to
OpenAI \cite{ASH9}. The simultaneous calculations build on
\cite{justin48}. ChatGPT and Codex assisted with the mathematical
analysis, drafting and checks. The manuscript awaits independent
specialist review.


\begin{thebibliography}{99}
\bibitem{chanAP} T.~H. Chan, \href{https://arxiv.org/abs/2210.00281}{Arithmetic progressions among powerful numbers}, arXiv:2210.00281 (2022), p.~1.

\bibitem{g18:emw} OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/The-Erdos-Mollin-Walsh-conjecture-and-gaps-in-powerful-progressions-December-14-2026/paper.pdf}{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions},
OpenAI Math Release, 14 December 2026, revision \texttt{d8a83e95f2},
Theorem~1.2 and Sections~15.2--15.4.

\bibitem{pham26} M. K. Pham, \href{https://hexagonmath.org/pdf/2612.04745v1}{Erd\H{o}s's conjecture on powerful consecutive products, powerful binomial coefficients, and sharp spectral exponents for powerful progressions}, Hexagon 2612.04745v1 (2026).

\bibitem{ASH9} OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{Absolute spectral height inequalities on the projective line},
OpenAI Math Release, 14 December 2026, revision \texttt{d8a83e95f2}.

\bibitem{span} justin (contributor), \href{https://hexagonmath.org/2612.02694v2}{Lower bounds for the span of three powerful numbers}, Hexagon 2612.02694v2, December 16, 2026.

\bibitem{justin48} justin (contributor),
\href{https://hexagonmath.org/pdf/2612.02830v1}{Explicit gaps between cube-full and powerful integers},
Hexagon 2612.02830v1, 16 December 2026, Sections~3--7 and Appendix~A.

\bibitem{Hotta9} K.~Zen-U Hotta,
\href{https://hexagonmath.org/2612.02415v1}{Beal's conjecture,
Pillai's equation and the strong Fermat--Catalan conjecture},
HexagonMath 2612.02415v1, December 2026.

\bibitem{wsparse} S.~Pineda Montoya,
\href{https://hexagonmath.org/pdf/2612.03176v1}{Excess multiplicities and sparse coordinates in a conditional rational abc bound},
Hexagon 2612.03176v1, 17 December 2026.

\bibitem{wcount} S.~Pineda Montoya,
\href{https://github.com/sapinedamo/Witt_ABC_Lean/tree/61a7dd962dd6e6a458c9af57d970f7987d65c02f}{Witt ABC Lean},
revision \texttt{61a7dd962dd6}, 2026,
\href{https://github.com/sapinedamo/Witt_ABC_Lean/blob/61a7dd962dd6e6a458c9af57d970f7987d65c02f/Reports/Counted.md}{counted bounds and combined declarations},
\texttt{WittABCIndependent.heightCounted}.

\bibitem{campanacode} S.~Pineda Montoya,
\emph{Weak Campana sums and powerful neighbours: computational material and verification records},
GitHub repository, 2026,
\href{https://github.com/sapinedamo/weak-campana-sums}{\nolinkurl{sapinedamo/weak-campana-sums}};
\href{https://github.com/sapinedamo/weak-campana-sums/tree/fa1e76192e718d47ae4d81727c3103efd4c4241d}{revision \texttt{fa1e76192e71}} (23 December 2026).

\end{thebibliography}
\end{document}